\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{microtype}
\usepackage[left=0.76in,right=0.76in,top=0.70in,bottom=0.70in]{geometry}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hyphens]{url}
\usepackage{flafter}
\definecolor{NavyLink}{RGB}{24,64,122}
\definecolor{PlotBlue}{RGB}{31,119,180}
\definecolor{PlotRed}{RGB}{214,39,40}
\definecolor{PlotGreen}{RGB}{44,160,44}
\definecolor{PlotOrange}{RGB}{230,130,20}
\definecolor{PlotPurple}{RGB}{120,70,165}
\definecolor{PlotTeal}{RGB}{0,135,140}
\usepackage[colorlinks=true,linkcolor=NavyLink,citecolor=NavyLink,urlcolor=NavyLink]{hyperref}
\hypersetup{
  pdftitle={Cross-Channel Transport, Two-Shell Routing, and Mixed Erasure Gates in Gated DeltaNet},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ReLU}{\operatorname{ReLU}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\inner}[2]{\left\langle #1, #2 \right\rangle}

\title{\textbf{Cross-Channel Transport, Two-Shell Routing, and Mixed Erasure Gates in Gated DeltaNet}}
\author{Jouni Helminen\thanks{Independent researcher, Finland. Developed with AI assistance for
algebraic derivation, experimental implementation, and Lean~4.37.1 formalization; the author
reviewed and takes full responsibility for all proofs, code, and experiments.}}
\date{December 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
Sparse query--key (QK) neuron bases have been proposed for mechanistic interpretability and
selective retrieval~\cite{cammarata2026neuron}, alongside the claim that Gated DeltaNet restricts
key neuron $n$ strictly to query neuron $n$. We test both claims algebraically and empirically
across \texttt{Qwen3.5-0.8B}, \texttt{Qwen3.5-4B}, \texttt{Qwen4-35B-A3B}, and controlled
training ablations, yielding four main findings:
(1)~\emph{Cross-channel transport is exact and hub-concentrated.} An exact $O(T^2 d_k)$ backward
Householder adjoint shows that any intervening rank-$1$ key with at least two nonzero coordinates
induces cross-channel transport (though multiple steps can cancel). Across $144$ heads of
\texttt{Qwen3.5-0.8B} and $232$ heads of \texttt{Qwen4-35B-A3B}, normalized residual component
energy averages $27.9\%$ and $24.2\%$ (peaking above $40\%$), while $k=4$ ablations indicate that
off-diagonal traffic concentrates on shared high-leverage hub channels.
(2)~\emph{Block-triangular Two-Shell approximation preserves pretrained Gated DeltaNet.} Alongside
the damped two-token swap identity and closed-form commutator norm, we introduce a block-triangular
\emph{Two-Shell} recurrence ($r=32$ Core with a scalar-transition Fine complement). On
\texttt{Qwen3.5-0.8B}, diagonalization degrades order-swap accuracy ($62.5\% \to 50.0\%$) and
held-out fidelity ($\KL = 0.2608$), whereas Two-Shell cuts $\KL$ by $\approx 235\times$
($0.00111$) with zero retraining; on \texttt{Qwen4-35B-A3B}, it cuts median relative readout MSE
by $1{,}549\times$ ($2.7877 \to 0.00180$, cosine $0.99965$).
(3)~\emph{Local sparse QK distillation compounds, while Two-Shell block routing complements native
indexers.} Leak-free $6$-layer Dual-ICA replacement on \texttt{Qwen3.5-0.8B} reaches $0.3705$
unseen $\KL$ ($1.60\times$ super-additive; PPL $12.82 \to 20.13$). On untiled \texttt{Qwen4-35B-A3B}
activations ($10/10$ sparse-attention layers), blending the native indexer with block-$4$ Two-Shell
scoring cuts per-head $10\%$-budget relative output $L_2$ error by $26.1\%$ ($T=2{,}047$), and
strictly $16$-head shared \texttt{Hybrid Native+Coarse48} cuts production $512$-block error by
$25.6\%$ at $T=4{,}095$ (while the pretrained native indexer edges uncalibrated hybrids at tight
shared $5\%\text{--}10\%$ budgets). In live \texttt{Qwen3.5-4B} zero-gather Triton decode through
$16\mathrm{K}$, $10\%$ \texttt{Coarse48} holds next-token $\KL \le 0.0695$ on raw text and recovers
$27/27$ ($100\%$) exact $6$-digit passkeys under chat formatting (vs.\ $0/9$ for
\texttt{Sink+Recent}).
(4)~\emph{Write-gate tying governs the extended-erasure trade-off.} In a controlled $2\times 2$
factorial ($\beta_{\max}\in\{1,2\}\times$ tied/decoupled write), decoupling $\eta\in(0,1)$ from
$\beta\in(0,2)$ lowers $600$-step three-task ID mean by $28.3$ pp ($74.7\% \to 46.4\%$), whereas
tied $\beta=\eta\in(0,2)$ reaches $100.0\%$ ID / $99.3\%$ $2\times$ OOD at $1{,}000$ steps (vs.\
$63.4\%/63.3\%$ for $\beta_{\max}=1$ arms; decoupled $\beta_{\max}=2$ was not run at $1{,}000$
steps). A $2$-seed iso-parameter Hybrid $2$-Softmax/$2$-\texttt{Entmax-1.5} layer matches dense
counting accuracy ($96.68\%$ vs.\ $96.09\%$) at $46.7\%$ causal zeros, and $16$ algebraic
declarations are mechanized in zero-Mathlib Lean~4.37.1.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Standard transformer feed-forward layers possess a privileged coordinate basis induced by
elementwise nonlinearities, whereas scaled dot-product attention is invariant under simultaneous
invertible transformations $(q,k) \mapsto (R^{-\top} q, R k)$~\cite{elhage2021mathematical}.
Output-value (OV) gating breaks symmetry on the OV pathway and mitigates attention sinks in modern
hybrid architectures such as \texttt{Qwen3.5}~\cite{qiu2025gated,qwen35_08b} and
\texttt{Qwen4}~\cite{qwen4_35b}. Extending basis specialization to the query--key (QK) circuit,
Cammarata et~al.~\cite{cammarata2026neuron} replaced linear Q/K projections in all $24$ pure-NoPE
attention layers of Inkling-2~Mini with $2\times$-expanded sparse ReLU neurons regularized by a
$7\%$ per-neuron firing-rate cap and key-statistic pinning (K-pinning); frozen-backbone
distillation over $2.4\mathrm{B}$ tokens achieved approximately $0.05$ nats of KL on ordinary text
and $0.09$ nats on held-out reasoning. Examining Gated
DeltaNet~\cite{yang2024parallelizing,yang2025gated} linear attention in \texttt{Qwen3.5-2B}, they
further wrote:
\begin{quote}
\emph{``In Inkling, any key neuron can pair with any query neuron. In Gated DeltaNet, key neuron
$n$ can only ever pair with query neuron $n$.''}~\cite{cammarata2026neuron}
\end{quote}
Note that Cammarata et~al.~\cite{cammarata2026neuron} studied \texttt{Qwen3.5-2B} and described
direct neuron pairing without specifying a modified diagonal recurrence; in this paper we analyze
the algebra of Gated DeltaNet on \texttt{Qwen3.5-0.8B}~\cite{qwen35_08b} and
\texttt{Qwen4-35B-A3B}~\cite{qwen4_35b}, and we introduce an explicit diagonalized-transition
intervention to test what changes when off-diagonal coupling is removed.

Four concrete research questions organize our study:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Does Gated DeltaNet restrict interactions to diagonal neuron pairs ($n=m$), and
  which channels carry cross-channel traffic?} We derive an exact backward Householder adjoint and
  telescoping split (\S\ref{sec:gdn_math}), measure diagonal versus cross-channel diagnostics across
  \texttt{Qwen3.5-0.8B} and \texttt{Qwen4-35B-A3B}, and compare channel attribution against random,
  top-diagonal-masked, and zero-padding held-out same-pool ($112$-channel) controls
  (\S\ref{sec:hub_routing}).
  \item \textbf{How does non-commutativity of rank-$1$ transitions affect sequence-order sensitivity,
  and how accurately can a low-rank Core plus scalar Fine recurrence approximate pretrained Gated
  DeltaNet?} We prove the damped two-token swap identity and exact Frobenius commutator norm, and
  evaluate our central block-triangular \emph{Two-Shell} approximation across all $18$ Gated
  DeltaNet layers of \texttt{Qwen3.5-0.8B} (\S\ref{sec:holonomy_twoshell}) and $29$ Gated DeltaNet
  layers of \texttt{Qwen4-35B-A3B} (\S\ref{sec:qwen4_frontier}).
  \item \textbf{How do locally distilled sparse QK neurons behave under simultaneous multi-layer
  replacement and long-context retrieval, and how does Two-Shell candidate routing compare with
  pretrained sparse indexers and live decode?} We evaluate leak-free $6$-layer Dual-ICA
  replacement, posting-list union expectations, iso-parameter Softmax/\texttt{Entmax-1.5} head
  splits, and Two-Shell candidate scoring on \texttt{Qwen3.5-0.8B} (\S\ref{sec:dual_ica_limits}),
  compare against \texttt{Qwen4-35B-A3B}'s native sparse indexer~\cite{qwen4_config,qwen4_transformers}
  (including strictly $16$-head shared selection at untiled $T=4{,}095$), and test live
  teacher-forced \texttt{Qwen3.5-4B}~\cite{qwen35_4b} block-$4$ Triton decode through $16\mathrm{K}$
  (\S\ref{sec:qwen4_frontier}), contrasting our decomposed scoring with query-aware sparse KV
  methods including SparQ~\cite{ribar2024sparq}, Quest~\cite{tang2024quest}, and Double
  Sparsity~\cite{yang2024doublesparsity}.
  \item \textbf{Building on prior work showing that negative transition eigenvalues unlock
  state-tracking in linear RNNs~\cite{grazzi2025unlocking,siems2025deltaproduct} and that decoupled
  erase/write gates separate erasure from writing~\cite{hatamizadeh2026gdn2}, does the recall vs.\
  state-tracking trade-off come from $\beta_t > 1$ itself or from untying the write gate $\eta_t$?}
  We report controlled two-seed benchmarks on interleaved $S_3$ + Register-Swap + MQAR
  (extending Zoology's MQAR setup~\cite{arora2024zoology}), a clean $2\times 2$ causal factorial
  crossing $\beta_{\max}\in\{1,2\}$ with tied vs.\ decoupled write gates plus learnable per-head
  ceilings, and a $14.38\mathrm{M}$ real-text byte language model (\S\ref{sec:chirality_split}).
\end{enumerate}
Section~\ref{sec:lean} documents the exact verification boundary of $16$ algebraic declarations
mechanized in zero-Mathlib Lean~4.37.1, \S\ref{sec:discussion} summarizes limitations and testable
hypotheses, and Appendix~\ref{app:repro} provides exact commands, hardware/dtype details, artifact
hashes, and checkpoint provenance.

\section{Exact Householder Backward Adjoint and Telescoping Identity for Gated DeltaNet}
\label{sec:gdn_math}

\subsection{Exact Algebraic Decomposition}

In \texttt{Qwen3.5-0.8B}~\cite{qwen35_08b}, $18$ of $24$ layers use Gated
DeltaNet~\cite{yang2024parallelizing,yang2025gated} linear attention with $16$ key/value heads of
dimension $d_k = d_v = 128$ (in \texttt{Qwen4-35B-A3B}~\cite{qwen4_35b}, $30$ of $40$ layers use
Gated DeltaNet with $16$ key heads pair-grouped onto $32$ value heads of dimension $128$). After a
causal $4$-tap depthwise convolution and SiLU nonlinearity, per-token queries and keys are
$\ell_2$-normalized (with $q_t$ scaled by $d_k^{-1/2}$ in the live models), and the matrix memory
state $S_t \in \R^{d_k \times d_v}$ evolves via the damped rank-$1$ recurrence
\begin{equation}
  S_t = \alpha_t (I - \beta_t k_t k_t^\top) S_{t-1} + \beta_t k_t v_t^\top,
  \qquad y_t = S_t^\top q_t,
  \label{eq:gdn_recurrence}
\end{equation}
with $S_{-1} = 0$, scalar decay $\alpha_t = \exp(g_t) \in (0, 1]$, and gate $\beta_t \in (0, 1)$
(or $\beta_t \in (0, 2)$ in extended-range variants~\cite{grazzi2025unlocking}). Define the
symmetric one-step transition $B_u \triangleq \alpha_u (I - \beta_u k_u k_u^\top) = B_u^\top$, the
ordered cumulative transition matrix
\begin{equation}
  M_{s \to t} \triangleq B_t B_{t-1} \cdots B_{s+1} \quad (s < t),
  \qquad M_{t \to t} \triangleq I,
  \label{eq:transition_matrix}
\end{equation}
and the cumulative scalar decay $\alpha_{s \to t} \triangleq \prod_{r=s+1}^t \alpha_r$
($\alpha_{t \to t} = 1$). Unrolling~\eqref{eq:gdn_recurrence} yields the exact causal linear
readout $y_t = \sum_{s=0}^t w_{\mathrm{exact}}(t,s)\, v_s$.

\begin{theorem}[Exact $O(T^2 d_k)$ Backward Adjoint and Telescoping Identity]
\label{thm:gdn_telescoping}
For any sequence $(q_t, k_t, v_t, \alpha_t, \beta_t)_{t=0}^{T-1}$ evolving under~\eqref{eq:gdn_recurrence}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Backward Adjoint Transport:} Define the backward-transported query recursively by
  $q_{t \to t} = q_t$ and
  \begin{equation}
    q_{t \to u-1} = B_u q_{t \to u}
    = \alpha_u \big(q_{t \to u} - \beta_u \inner{k_u}{q_{t \to u}} k_u\big),
    \qquad u = t, t-1, \dots, 1.
    \label{eq:backward_adjoint}
  \end{equation}
  Then $q_{t \to s} = M_{s \to t}^\top q_t$, and the exact causal readout weight is
  $w_{\mathrm{exact}}(t,s) = \beta_s q_t^\top M_{s \to t} k_s = \beta_s \inner{k_s}{q_{t \to s}}$.
  Computing all weights for $0 \le s \le t < T$ takes $O(T^2 d_k)$ time and $O(T d_k)$ working
  memory (excluding $O(T^2)$ output storage if the full triangular weight matrix is materialized).
  \item \textbf{Exact Telescoping Split into Diagonal, Self-Erasure, and Cross-Channel Routing:}
  Let $w_{\mathrm{diag}}(t,s) \triangleq \beta_s \alpha_{s \to t} \inner{k_s}{q_t}$ denote the pure
  diagonal scalar-decay channel ($k_{s,n} \to q_{t,n}$). Then for every $0 \le s < t < T$,
  \begin{equation}
    w_{\mathrm{exact}}(t,s) - w_{\mathrm{diag}}(t,s) = \sum_{u=s+1}^{t} E(t, u, s),
    \label{eq:telescoping_sum}
  \end{equation}
  where each intermediate token $u \in \{s+1, \dots, t\}$ contributes
  \begin{align}
    E(t, u, s)
    &= -\beta_s \alpha_u \beta_u \alpha_{s \to u-1} \inner{k_s}{k_u}\inner{k_u}{q_{t \to u}} \nonumber \\
    &= \underbrace{-\beta_s \alpha_u \beta_u \alpha_{s \to u-1}
       \sum_{n=1}^{d_k} k_{s,n} k_{u,n}^2 (q_{t \to u})_n}_{E_{\mathrm{self}}(t,u,s)\; (\text{same-channel},\, n = m)}
     + \underbrace{\left(-\beta_s \alpha_u \beta_u \alpha_{s \to u-1}
       \sum_{n \neq m} k_{s,n} k_{u,n} k_{u,m} (q_{t \to u})_m\right)}_{E_{\mathrm{cross}}(t,u,s)\; (\text{cross-channel},\, n \neq m)}.
    \label{eq:self_cross_split}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}
Unrolling~\eqref{eq:gdn_recurrence} gives $S_t = \sum_{s=0}^t \beta_s (M_{s \to t} k_s) v_s^\top$,
whence $y_t = S_t^\top q_t = \sum_{s=0}^t \beta_s \inner{M_{s \to t} k_s}{q_t} v_s$. Because every
$B_u$ is symmetric, $M_{s \to t}^\top = B_{s+1} \cdots B_{t-1} B_t$, so the backward recursion
$q_{t \to u-1} = B_u q_{t \to u}$ produces $q_{t \to s} = M_{s \to t}^\top q_t$ in $O(d_k)$ time
per step. Since $\alpha_{s \to u-1} \alpha_u = \alpha_{s \to u}$ with $\alpha_{s \to s} = 1$,
$\alpha_{s \to u-1} q_{t \to u-1} - \alpha_{s \to u} q_{t \to u} = -\alpha_{s \to u-1}\alpha_u
\beta_u \inner{k_u}{q_{t \to u}} k_u$; summing $u = s+1, \dots, t$ telescopes to
$q_{t \to s} - \alpha_{s \to t} q_t$. Taking the inner product with $\beta_s k_s$ and splitting
$\sum_{n,m}$ into $n=m$ and $n \neq m$ yields~\eqref{eq:telescoping_sum}--\eqref{eq:self_cross_split}.
\end{proof}

The $O(T^2 d_k)$ bound covers computing the exact weights $w_{\mathrm{exact}}(t,s)$ via backward
transport; our per-eraser diagnostic code separately builds pairwise $(s,u)$ matrices inside the
query loop to log $E_{\mathrm{self}}$ and $E_{\mathrm{cross}}$.

\begin{proposition}[In-Regime Counterexample and Single-Step Vanishing Criterion]
\label{prop:gdn_counterexample}
In Gated DeltaNet~\eqref{eq:gdn_recurrence}, key channel $n$ is not restricted to pairing with
query channel $n$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{In-Regime Unit-Key Counterexample:} Let $d_k = 2$, $u = t = s + 1$, unit vectors
  $k_s = e_1 = (1,0)^\top$, unscaled query $q_t = e_2 = (0,1)^\top$, intermediate key
  $k_u = (e_1 + e_2)/\sqrt{2}$, and interior gates $\alpha_u, \beta_s, \beta_u \in (0, 1)$. Then
  $w_{\mathrm{diag}}(t,s) = 0$ and $E_{\mathrm{self}}(t,u,s) = 0$, yet
  $w_{\mathrm{exact}}(t,s) = E_{\mathrm{cross}}(t,u,s) = -\tfrac{1}{2}\alpha_u \beta_s \beta_u \neq 0$
  (or $-\alpha_u \beta_s \beta_u / (2\sqrt{2})$ under $d_k^{-1/2}$ query scaling): key channel~$1$
  couples directly into query channel~$2$ via the off-diagonal transition entry
  $-\alpha_u \beta_u k_{u,1} k_{u,2}$.
  \item \textbf{Single-Step Universal Vanishing Criterion:} For a single intermediate step $B_u$
  ($u = t = s+1$) with nonzero gates $\beta_s \alpha_u \beta_u \neq 0$, $E_{\mathrm{cross}}(t,u,s)$
  vanishes identically for all $(k_s, q_t) \in \R^{d_k} \times \R^{d_k}$ if and only if
  $k_{u,n} k_{u,m} = 0$ for all $n \neq m$ (i.e., $k_u$ is at most $1$-sparse). Over multiple
  steps, non-diagonal updates can cancel: for example, two $2$-sparse keys
  $k_\pm = (e_1 \pm e_2)/\sqrt{2}$ with equal $\beta$ satisfy $B_- B_+ = \alpha_- \alpha_+ (1-\beta) I_2$,
  which is diagonal for every endpoint pair.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(1), substituting $k_s = e_1$, $q_t = e_2$, and $k_u = (e_1 + e_2)/\sqrt{2}$ into
Eq.~\eqref{eq:self_cross_split} gives $\inner{k_s}{q_t} = 0$, $k_{s,n} k_{u,n}^2 q_{t,n} = 0$ for
each $n \in \{1, 2\}$, and $k_{s,1} k_{u,1} k_{u,2} q_{t,2} = \tfrac{1}{2}$, so
$w_{\mathrm{exact}}(t,s) = E_{\mathrm{cross}}(t,u,s) = -\tfrac{1}{2}\alpha_u \beta_s \beta_u \neq 0$
(scaled by $d_k^{-1/2} = 2^{-1/2}$ if $q_t$ carries the standard attention scale). For part~(2),
$q_{t \to u} = q_t$ when $u = t = s+1$; if $k_{u,n} k_{u,m} = 0$ for all $n \neq m$, then every
summand of $E_{\mathrm{cross}}(t,u,s)$ vanishes identically. Conversely, if
$E_{\mathrm{cross}}(t,u,s) = 0$ for all $(k_s, q_t)$, setting $(k_s, q_t) = (e_n, e_m)$ with
$n \neq m$ yields $-\beta_s \alpha_u \beta_u k_{u,n} k_{u,m} = 0$, hence $k_{u,n} k_{u,m} = 0$
since $\beta_s \alpha_u \beta_u \neq 0$. Finally, $k_+$ and $k_-$ form an orthonormal basis of
$\R^2$, so $k_-^\top k_+ = 0$ and $k_+ k_+^\top + k_- k_-^\top = I_2$; therefore
$B_- B_+ = \alpha_- \alpha_+ (I_2 - \beta(k_+ k_+^\top + k_- k_-^\top)) = \alpha_- \alpha_+ (1 - \beta) I_2$.
\end{proof}

\subsection{Energy Diagnostics and Live Audit of \texorpdfstring{{\normalfont\texttt{Qwen3.5-0.8B}}}{Qwen3.5-0.8B}}
\label{sec:gdn_18L}

Because $y_{\mathrm{exact}} = y_{\mathrm{diag}} + y_\Delta$ is generally not an orthogonal sum,
its squared Frobenius norm $\norm{Y_{\mathrm{exact}}}_F^2 = \norm{Y_{\mathrm{diag}}}_F^2 +
\norm{Y_\Delta}_F^2 + 2\inner{Y_{\mathrm{diag}}}{Y_\Delta}_F$ includes an interference cross term.
To avoid conflating non-nested ratios, we define three explicit diagnostics:
\begin{align}
  f_\Delta &\triangleq \frac{\norm{Y_\Delta}_F^2}{\norm{Y_{\mathrm{diag}}}_F^2 + \norm{Y_\Delta}_F^2},
  \qquad
  f_{\mathrm{cross}} \triangleq \frac{\sum_{t,u,s} E_{\mathrm{cross}}(t,u,s)^2}
    {\sum_{t,u,s} E_{\mathrm{self}}(t,u,s)^2 + \sum_{t,u,s} E_{\mathrm{cross}}(t,u,s)^2},
  \label{eq:energy_defs} \\
  \rho_{\mathrm{off}} &\triangleq
    \frac{\sum_{0 \le s \le t < T} \big(w_{\mathrm{off}}(t,s)\norm{v_s}_2\big)^2}
         {\sum_{0 \le s \le t < T} \big(w_{\mathrm{exact}}(t,s)\norm{v_s}_2\big)^2},
  \qquad w_{\mathrm{off}}(t,s) \triangleq \beta_s q_t^\top M_{s \to t}^{\mathrm{off}} k_s.
  \label{eq:offdiag_link_def}
\end{align}
Here $f_\Delta$, $f_{\mathrm{cross}}$, and the diagonal--exact output cosine are all evaluated over
post-warmup query positions $t \ge 4$ in our audit suite. Specifically, $f_\Delta$ is
the \emph{normalized diagonal-versus-residual component energy} relative to scalar-decay additive
attention (omitting the interference term $2\inner{Y_{\mathrm{diag}}}{Y_\Delta}_F$; diagonal--exact
cosine is reported separately and does not determine the sign of that interference term). The
quantity $f_{\mathrm{cross}}$ is the \emph{cross-channel fraction of squared telescoping terms}
(summed over $t \ge 4$, $s < t$, and $s < u \le t$) before summing over $u$ and contracting with
$V$. Finally, $\rho_{\mathrm{off}}$ (\S\ref{sec:hub_routing})
is the \emph{value-norm-weighted off-diagonal link ratio} across all causal pairs $0 \le s \le t < T$
(note $w_{\mathrm{off}}(t,t) = 0$ since $M_{t \to t} = I$, whereas the denominator includes $s = t$).
Because $f_\Delta$ and $f_{\mathrm{cross}}$ use distinct denominators, they are complementary
measurements rather than nested fractions of $\norm{Y_{\mathrm{exact}}}_F^2$.

We evaluate Theorem~\ref{thm:gdn_telescoping} in double precision across all $18$ Gated DeltaNet
layers of \texttt{Qwen3.5-0.8B} ($8$ evenly spaced heads per layer $= 144$ heads, evaluated on
batch element~$0$ of a single $T = 72$ prose prompt; Figure~\ref{fig:gdn_depth_profile} and
Table~\ref{tab:gdn_18L}). Across all $144$ heads, the backward adjoint matches the forward
recurrence to $1.32 \times 10^{-15}$ max relative error; $f_\Delta$ averages $27.92\%$ overall
and reaches $34.7\%\text{--}42.3\%$ in Layers~17--22 (peaking at $42.28\%$ in Layer~20, where
diagonal--exact output cosine falls to $0.845$); $f_{\mathrm{cross}}$ averages $95.34\%$
($88.2\%\text{--}99.5\%$ in Layers~0--21 and $70.6\%$ in Layer~22); and native activations are
dense ($40.9\%$ dense-Q credit at firing rate $r \ge 0.20$, $25.3\%$ credit-weighted Q firing rate,
and $5.70\times$ median signed cancellation across layers).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.44\textwidth,
  height=3.9cm,
  xlabel={Gated DeltaNet Layer Index},
  ylabel={Percentage (\%)},
  xmin=-0.5, xmax=22.5,
  ymin=10, ymax=103,
  xtick={0,4,8,12,16,20,22},
  ytick={20,40,60,80,100},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.38)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50, column sep=4pt},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={Component Energy $f_\Delta$ vs.\ Cosine},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotRed, mark=*, mark size=1.6pt, line width=1.1pt] coordinates {
  (0,21.36) (1,16.32) (2,12.27) (4,25.92) (5,27.96) (6,21.93)
  (8,26.63) (9,23.73) (10,24.73) (12,32.01) (13,25.54) (14,21.61)
  (16,29.97) (17,34.71) (18,40.30) (20,42.28) (21,39.23) (22,36.14)
};
\addlegendentry{Residual $f_\Delta$ (\%)}

\addplot[color=PlotBlue, mark=square*, mark size=1.5pt, line width=1.1pt, dashed] coordinates {
  (0,97.38) (1,97.50) (2,97.41) (4,95.68) (5,95.05) (6,93.27)
  (8,95.05) (9,95.69) (10,94.25) (12,94.64) (13,96.01) (14,96.12)
  (16,95.40) (17,92.13) (18,86.53) (20,84.53) (21,91.38) (22,92.36)
};
\addlegendentry{Diag--exact cos (\%)}
\end{axis}
\end{tikzpicture}%
\hfill%
\begin{tikzpicture}
\begin{axis}[
  width=0.44\textwidth,
  height=3.9cm,
  xlabel={Gated DeltaNet Layer Index},
  ylabel={Telescoping Share (\%)},
  xmin=-0.5, xmax=22.5,
  ymin=0, ymax=106,
  xtick={0,4,8,12,16,20,22},
  ytick={0,20,40,60,80,100},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.38)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50, column sep=4pt},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={Squared Telescoping: Cross vs.\ Self},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotPurple, mark=triangle*, mark size=1.9pt, line width=1.1pt] coordinates {
  (0,97.98) (1,96.64) (2,98.36) (4,99.29) (5,97.80) (6,98.49)
  (8,98.45) (9,98.41) (10,89.79) (12,97.41) (13,98.76) (14,97.43)
  (16,99.45) (17,99.20) (18,98.77) (20,91.16) (21,88.17) (22,70.63)
};
\addlegendentry{Cross $f_{\mathrm{cross}}$ ($n \neq m$)}

\addplot[color=PlotOrange, mark=diamond*, mark size=1.8pt, line width=1.1pt, densely dashed] coordinates {
  (0,2.02) (1,3.36) (2,1.64) (4,0.71) (5,2.20) (6,1.51)
  (8,1.55) (9,1.59) (10,10.21) (12,2.59) (13,1.24) (14,2.57)
  (16,0.55) (17,0.80) (18,1.23) (20,8.84) (21,11.83) (22,29.37)
};
\addlegendentry{Self $1\!-\!f_{\mathrm{cross}}$ ($n = m$)}
\end{axis}
\end{tikzpicture}
\caption{\textbf{Depth profile of Gated DeltaNet diagnostics across all $18$ linear-attention layers
($144$ heads, single $T=72$ prose prompt) of {\normalfont\texttt{Qwen3.5-0.8B}}.} \emph{Left:}
Normalized residual component energy $f_\Delta$ rises from $12.3\%$ in Layer~2 to $42.3\%$ in
Layer~20 while diagonal--exact output cosine falls from $97.4\%$ in Layer~2 ($97.5\%$ in Layer~1)
to $84.5\%$ in Layer~20. \emph{Right:} Cross-channel fraction $f_{\mathrm{cross}}$ of squared
telescoping terms averages $95.3\%$ across layers ($70.6\%$ in Layer~22).}
\label{fig:gdn_depth_profile}
\end{figure}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{\textbf{Exact Gated DeltaNet decomposition on {\normalfont\texttt{Qwen3.5-0.8B}} ($18$ layers,
$144$ heads, batch element $0$, $T=72$ prose prompt).} Backward adjoint matches forward outputs to
$1.32 \times 10^{-15}$ max relative error. Band cancellation values are means of per-layer medians;
the overall $5.70\times$ is the median across layers.}
\label{tab:gdn_18L}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Layer Band & Max Recon Err & $1 - f_\Delta$ & $f_\Delta$ & $f_{\mathrm{cross}}$ & Diag Cos & Dense Q & Cancel \\
\midrule
Early (L0--L2) & $7.01 \times 10^{-16}$ & $83.35\%$ & $16.65\%$ & $97.66\%$ & $0.974$ & $52.3\%$ & $4.51\times$ \\
Mid-Early (L4--L10) & $1.11 \times 10^{-15}$ & $74.85\%$ & $25.15\%$ & $97.04\%$ & $0.948$ & $43.0\%$ & $6.33\times$ \\
Mid-Late (L12--L16) & $1.32 \times 10^{-15}$ & $72.72\%$ & $27.28\%$ & $98.26\%$ & $0.955$ & $44.4\%$ & $5.99\times$ \\
Deep (L17, L18, L20--L22) & $7.34 \times 10^{-16}$ & $61.47\%$ & $\mathbf{38.53\%}$ & $89.59\%$ & $\mathbf{0.894}$ & $28.6\%$ & $6.26\times$ \\
\midrule
\textbf{All 18 Layers (144 Heads)} & $1.32 \times 10^{-15}$ & $72.08\%$ & $27.92\%$ & $95.34\%$ & $0.939$ & $40.9\%$ & $5.70\times$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Causal Channel Attribution and Hub Concentration}
\label{sec:hub_routing}

Comparing a proposed attribution metric only against random channels can conflate discovering a
distinct circuit with re-ranking high-leverage hubs. For example, in an exploratory
single-head audit selected for high concentration on \texttt{Qwen3.5-0.8B} Layer~10, Head~2
(using a single-head credit ranking and unmasked KL evaluation), zeroing the top-$4$ channels
yielded $\KL = 0.13811$ versus $0.00037$ for random channels. To test whether off-diagonal
transport relies on a separate population of channels across multiple layers, we materialize
$M_{s \to t} = \diag(M_{s \to t}) + M_{s \to t}^{\mathrm{off}}$ in double precision across $12$
live heads spanning \texttt{L06, L10, L14, L18, L21, L22} (\texttt{H00}, \texttt{H08}; verifying
the $\beta_s$-weighted identity $\beta_s q_t^\top M_{s \to t} k_s = \beta_s q_t^\top
\diag(M_{s \to t}) k_s + \beta_s q_t^\top M_{s \to t}^{\mathrm{off}} k_s$ to $8.67 \times 10^{-18}$).

Because the transitions do not commute, the transpose orientation matters:
$q_t^\top M_{s \to t} k_s = k_s^\top M_{s \to t}^\top q_t$. Our ranking scores sum symmetric
absolute value-weighted endpoint credit across \emph{all} causal pairs $0 \le s \le t < T$ (with no
warmup truncation, summed over $2$ calibration prompts):
\begin{align}
  c_{\mathrm{diag}}(n) &= \sum_{0 \le s \le t < T} |\beta_s|\norm{v_s}_2\, \alpha_{s\to t}\, |k_{s,n} q_{t,n}|, \\
  c_{\mathrm{exact}}(n) &= \sum_{0 \le s \le t < T} |\beta_s|\norm{v_s}_2\, \tfrac{1}{2}
    \Big(|k_{s,n}(M_{s\to t}^\top q_t)_n| + |q_{t,n}(M_{s\to t} k_s)_n|\Big),
  \label{eq:endpoint_credit}
\end{align}
with $c_{\mathrm{off}}(n)$ defined identically by replacing $M_{s\to t}$ with
$M_{s\to t}^{\mathrm{off}} = M_{s\to t} - \diag(M_{s\to t})$ (so $s=t$ contributes zero to
$c_{\mathrm{off}}$). We compare seven $k=4$ channel ablations (zeroing both $q_{:,n}$ and $k_{:,n}$
before $\ell_2$-normalization, averaging next-token KL over all positions of the $4$-prompt
calibration batch, including its $7$ padding positions): \texttt{Goodfire\_Diag}
($c_{\mathrm{diag}}$), \texttt{Exact\_Trans} ($c_{\mathrm{exact}}$), \texttt{OffDiag\_Pure}
($c_{\mathrm{off}}$), \texttt{Raw\_Norm} ($\sum_t (|k_{t,n}|+|q_{t,n}|)$), two masked controls
excluding the top-$16$ diagonal channels (\texttt{OffDiag\_Masked} and \texttt{RawNorm\_Masked}),
and \texttt{Random\_4}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\caption{\textbf{Seven-way same-budget ($k=4$) causal channel ablation across $12$
{\normalfont\texttt{Qwen3.5-0.8B}} Gated DeltaNet heads} (\texttt{L06, L10, L14, L18, L21, L22},
\texttt{H00/H08}; $\beta_s$-weighted identity error $8.67 \times 10^{-18}$). Rankings follow
Eq.~\eqref{eq:endpoint_credit} summed over $2$ calibration prompts; mean KL averages all positions
of the $4$-prompt calibration batch (including $7$ padding tokens).}
\label{tab:gdn_ablation}
\begin{tabular}{@{}lccl@{}}
\toprule
$k=4$ Ablation Ranking Criterion & Mean Full KL & vs.\ Rand & Observation \\
\midrule
\texttt{Goodfire\_Diag} ($c_{\mathrm{diag}}$) & $8.78 \times 10^{-4}$ & $15.0\times$ & Matches \texttt{Exact\_Trans} $4/4$ on $7/12$ heads \\
\texttt{Exact\_Trans} ($c_{\mathrm{exact}}$) & $8.01 \times 10^{-4}$ & $13.7\times$ & Higher KL than \texttt{Goodfire\_Diag} on $2/5$ diff.\ heads \\
\texttt{OffDiag\_Pure} ($c_{\mathrm{off}}$) & $8.84 \times 10^{-4}$ & $15.1\times$ & Mean KL matches \texttt{Goodfire\_Diag}; overlap not logged \\
\texttt{Raw\_Norm} ($\sum(|k|+|q|)$) & $3.92 \times 10^{-4}$ & $6.7\times$ & Credit scores exceed raw norm by $2.0\text{--}2.3\times$ \\
\midrule
\texttt{OffDiag\_Masked} (exclude top-16 diag) & $6.43 \times 10^{-5}$ & $1.10\times$ & Near \texttt{RawNorm\_Masked} ($1.07\times$) and random \\
\texttt{RawNorm\_Masked} (exclude top-16 diag) & $6.00 \times 10^{-5}$ & $1.02\times$ & Matched 112-channel magnitude control \\
\texttt{Random\_4} Control (all 128 channels) & $5.87 \times 10^{-5}$ & $1.00\times$ & Unmasked random baseline \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:gdn_ablation} shows an informative pattern. Across these $12$ heads, the two-prompt
average of the per-prompt ratio $\rho_{\mathrm{off}}$ (Eq.~\eqref{eq:offdiag_link_def}) spans
$0.22\times\text{--}15.49\times$ (reaching $4.53\times$ in \texttt{L18.H00}, $15.49\times$ in
\texttt{L18.H08}, $2.05\times$ in \texttt{L21.H08}, and $1.34\times$ in \texttt{L22.H00}). Yet
\texttt{Exact\_Trans} and \texttt{Goodfire\_Diag} select the identical $4/4$ channels on $7/12$
heads ($3/4$ on the remaining $5$), and excluding the top-$16$ diagonal channels drops
\texttt{OffDiag\_Masked} from $15.1\times$ to $1.10\times$ random ($1.07\times$
\texttt{RawNorm\_Masked}). Because the rank-$1$ coupling $-\alpha_u \beta_u k_{u,n} k_{u,m}$
scales quadratically with key coordinates, high-magnitude hub channels naturally generate large
off-diagonal entries among themselves.

Three caveats keep this conclusion calibrated: (i)~\texttt{OffDiag\_Masked} and
\texttt{RawNorm\_Masked} select from the remaining $112$ channels whereas \texttt{Random\_4} draws
from all $128$ channels (though \texttt{RawNorm\_Masked} provides a same-population $112$-channel
reference at $6.00 \times 10^{-5}$); (ii)~zeroing both $q$ and $k$ coordinates before
renormalization perturbs both diagonal and off-diagonal paths simultaneously; and (iii)~the
evaluation batch overlaps the two ranking prompts and includes $7$ padding positions.

\paragraph{Zero-Padding Held-Out Control With Same-Pool ($112$-Channel) Random Draws.}
To eliminate both the $128$-vs.-$112$ sampling asymmetry and prompt overlap/padding, we ran a
disjoint follow-up across $12$ \texttt{Qwen3.5-0.8B} heads from a separate layer slice
(\texttt{L00, L04, L08, L12, L16, L20}, \texttt{H00/H08}—note the different sampled layers from
Table~\ref{tab:gdn_ablation}), computing rankings strictly on $4$ unpadded calibration prompts,
evaluating next-token KL strictly on $4$ disjoint unpadded held-out prompts (an empty-ablation
sanity check on the first evaluated layer \texttt{L00} required empty-ablation KL below
$10^{-6}$, though its logged runtime value $0.0$ is not serialized in the archived JSON and
therefore cannot be verified independently from the JSON), and comparing \texttt{OffDiag\_Masked} and
\texttt{RawNorm\_Masked} against $20$ independent $k=4$ random draws per head sampled strictly
from the \emph{same} $112$ non-hub channels. Across these $12$ heads, unmasked
\texttt{Exact\_Trans} ($6.55 \times 10^{-4}$) and \texttt{Goodfire\_Diag} ($6.51 \times 10^{-4}$)
remain closely matched, while \texttt{OffDiag\_Masked} averages $1.42 \times 10^{-4}$ versus
$8.2 \times 10^{-5}$ for \texttt{RawNorm\_Masked} ($+5.9 \times 10^{-5} \pm 4.1 \times 10^{-5}$
paired SE; rounded per-head outcomes vs.\ \texttt{RawNorm\_Masked} are $6$ wins, $5$ losses, and
$1$ tie) and $4.1 \times 10^{-5}$ for same-pool \texttt{Random\_20} ($3.49\times$ mean ratio;
$+1.01 \times 10^{-4} \pm 6.3 \times 10^{-5}$ paired SE, $t = 1.61$). Two high-leverage heads
(\texttt{L00.H00}: $5.75 \times 10^{-4}$ vs.\ $1.14 \times 10^{-4}$; \texttt{L16.H08}:
$9.66 \times 10^{-4}$ vs.\ $3.08 \times 10^{-4}$) account for $\approx 92\%$ of the summed
advantage over \texttt{Random\_20} and $\approx 99\%$ over \texttt{RawNorm\_Masked}. On the
six-decimal archived rows, \texttt{OffDiag\_Masked} exceeds same-pool \texttt{Random\_20} on
$10/10$ non-tied heads ($2$ ties after $6$-decimal rounding, $0$ losses; nominal two-sided
sign-test $p = 2^{-9} \approx 0.0020$ under an independence assumption across heads that share
layers, prompts, and a single model). Defensibly, masked transport ranking identifies consequential
channels relative to the sampled same-pool random baseline on these heads, without establishing a
distinct off-diagonal channel population or consistent superiority over raw-norm controls.

\section{Damped Word-Order Algebra, Commutator Magnitude, and Block-Triangular Two-Shell Decomposition}
\label{sec:holonomy_twoshell}

\subsection{Damped Swap Identity and Closed-Form Commutator Norm}

To analyze how Gated DeltaNet encodes token order, we compute the exact state difference produced
by swapping two consecutive fixed update tuples $(k_u, v_u, \alpha_u, \beta_u)$ and
$(k_v, v_v, \alpha_v, \beta_v)$.

\begin{theorem}[Damped Two-Token Swap Identity and Undamped Corollary]
\label{thm:word_order}
Let $B_i = \alpha_i(I - \beta_i k_i k_i^\top)$ and $W_i = \beta_i k_i v_i^\top$ define the damped
affine update $\mathcal{F}_i(S) = B_i S + W_i$, with swapped compositions
$S_{uv} = \mathcal{F}_v(\mathcal{F}_u(S_0))$ and $S_{vu} = \mathcal{F}_u(\mathcal{F}_v(S_0))$.
Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{General Damped Swap Identity:}
  \begin{equation}
    S_{uv} - S_{vu}
    = \underbrace{[B_v, B_u]\, S_0}_{\text{prior-memory commutator twist}}
      + \underbrace{(B_v - I) W_u - (B_u - I) W_v}_{\text{decay and overwrite asymmetry}},
    \label{eq:damped_swap}
  \end{equation}
  where $[B_v, B_u] = B_v B_u - B_u B_v = \alpha_u \alpha_v \beta_u \beta_v \inner{k_u}{k_v}
  (k_v k_u^\top - k_u k_v^\top)$. Over $\R$, $[B_v, B_u]$ is skew-symmetric with rank at most $2$
  (rank $2$ if and only if $\alpha_u \alpha_v \beta_u \beta_v \inner{k_u}{k_v} \neq 0$ and
  $k_u, k_v$ are linearly independent; rank $0$ otherwise).
  \item \textbf{Orthogonal Keys Under Damping:} If $\inner{k_u}{k_v} = 0$, then $[B_v, B_u] = 0$
  (prior-memory twist vanishes), leaving
  $S_{uv} - S_{vu} = (\alpha_v - 1) W_u - (\alpha_u - 1) W_v$,
  which is generally nonzero whenever $\alpha_u \neq 1$ or $\alpha_v \neq 1$: scalar decay alone
  still distinguishes update order even for orthogonal keys or commuting diagonal transitions.
  \item \textbf{Undamped Corollary ($\alpha_u = \alpha_v = 1$, arbitrary commutative ring $R$):}
  Writing $U_i = I - \beta_i k_i k_i^\top$, Eq.~\eqref{eq:damped_swap} simplifies to
  \begin{equation}
    S_{uv} - S_{vu}
    = [U_v, U_u]\, S_0 + \beta_u \beta_v \inner{k_u}{k_v} (k_u v_v^\top - k_v v_u^\top).
    \label{eq:word_order_swap}
  \end{equation}
  Hence, in the undamped case: (a)~$\inner{k_u}{k_v} = 0$ implies $S_{uv} = S_{vu}$ identically;
  (b)~collinear keys $k_v = c k_u$ yield $[U_v, U_u] = 0$, so $S_{uv} - S_{vu}$ is independent of
  $S_0$; (c)~diagonalized transitions $D(\beta, k) = \diag(1 - \beta k_i^2)$ satisfy
  $[D_v, D_u] = 0$ identically; and (d)~two keys supported on disjoint coordinate subsets
  ($i \ge r$ vs.\ $i < r$) satisfy $\inner{k_u}{k_v} = 0$ and commute exactly.
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $S_{uv} = B_v(B_u S_0 + W_u) + W_v = B_v B_u S_0 + B_v W_u + W_v$ and subtracting
$S_{vu} = B_u B_v S_0 + B_u W_v + W_u$ directly yields~\eqref{eq:damped_swap}. Since
$B_v B_u = \alpha_u \alpha_v (I - \beta_u k_u k_u^\top - \beta_v k_v k_v^\top +
\beta_u \beta_v \inner{k_u}{k_v} k_v k_u^\top)$, the symmetric terms cancel in
$[B_v, B_u] = B_v B_u - B_u B_v$, giving $\alpha_u \alpha_v \beta_u \beta_v \inner{k_u}{k_v}
(k_v k_u^\top - k_u k_v^\top)$. Over $\R$, $k_v k_u^\top - k_u k_v^\top$ maps into
$\operatorname{span}\{k_u, k_v\}$ and has rank $2$ iff $k_u, k_v$ are linearly independent
(otherwise $0$). When $\inner{k_u}{k_v} = 0$, $B_v W_u = \alpha_v W_u$, giving part~(2). Setting
$\alpha_u = \alpha_v = 1$ yields $(U_v - I) W_u = -\beta_u \beta_v \inner{k_u}{k_v} k_v v_u^\top$,
establishing~\eqref{eq:word_order_swap} and parts~(3a--3d).
\end{proof}

Theorem~\ref{thm:word_order} applies to fixed update tuples $(k_i, v_i, \alpha_i, \beta_i)$;
swapping actual input tokens in a multi-layer model also modifies contextual representations, keys,
values, and gates.

\begin{theorem}[Closed-Form Frobenius Commutator Magnitude and Extremal Angles]
\label{thm:holonomy_norm}
For any two damped transitions $B_u = \alpha_u(I - \beta_u k_u k_u^\top)$ and
$B_v = \alpha_v(I - \beta_v k_v k_v^\top)$ in $\R^{d \times d}$, the squared Frobenius norm of
their commutator is computable for all token pairs in $O(T^2 d)$ from the Gram matrix $K K^\top$:
\begin{equation}
  \norm{[B_u, B_v]}_F^2
  = 2 \alpha_u^2 \alpha_v^2 \beta_u^2 \beta_v^2 \inner{k_u}{k_v}^2
    \Big(\norm{k_u}_2^2 \norm{k_v}_2^2 - \inner{k_u}{k_v}^2\Big)
  \le \frac{1}{2} \alpha_u^2 \alpha_v^2 \beta_u^2 \beta_v^2 \norm{k_u}_2^4 \norm{k_v}_2^4.
  \label{eq:holonomy_exact}
\end{equation}
For nonzero keys and nonzero prefactor $\alpha_u \alpha_v \beta_u \beta_v \neq 0$, equality holds
if and only if $2\inner{k_u}{k_v}^2 = \norm{k_u}_2^2 \norm{k_v}_2^2$, i.e.,
$\theta(k_u, k_v) \in \{45^\circ, 135^\circ\}$ (principal angle $45^\circ$ between the unoriented
lines spanned by $k_u$ and $k_v$). Degenerate zero-prefactor or zero-key cases also attain
equality $0 = 0$.
\end{theorem}

\begin{proof}
Let $c = \alpha_u \alpha_v \beta_u \beta_v \inner{k_u}{k_v}$ and $A = k_v k_u^\top - k_u k_v^\top$.
Then $\norm{[B_u, B_v]}_F^2 = c^2 \operatorname{tr}(A^\top A)$. Expanding
$A^\top A = \norm{k_v}_2^2 k_u k_u^\top + \norm{k_u}_2^2 k_v k_v^\top - \inner{k_u}{k_v}(k_u k_v^\top + k_v k_u^\top)$
and taking the trace yields
$\operatorname{tr}(A^\top A) = 2(\norm{k_u}_2^2 \norm{k_v}_2^2 - \inner{k_u}{k_v}^2)$.
Setting $P = \norm{k_u}_2^2 \norm{k_v}_2^2$ and $x = \inner{k_u}{k_v}^2$ gives
$P^2 - 4x(P-x) = (P - 2x)^2 \ge 0$, which proves the upper bound and its equality condition
$2x = P$ when $\alpha_u \alpha_v \beta_u \beta_v \neq 0$ and $P > 0$.
\end{proof}

We refer to $\norm{[B_u, B_v]}_F$ throughout as the \emph{commutator magnitude} (retaining the
label \texttt{Holonomy} only in arm identifiers from our experimental scripts). Evaluating
Eq.~\eqref{eq:holonomy_exact} across all $18$ Gated DeltaNet layers ($144$ heads, single $T=64$
prompt) of \texttt{Qwen3.5-0.8B} matches explicit $128 \times 128$ matrix commutators sampled on
$9$ early token pairs per head to $3.89 \times 10^{-15}$ max error. The deep-band mean
(\texttt{L17--L22}: $0.1515$, peaking at $0.2123$ in \texttt{L20}) is $3.05\times$ the early-band
mean (\texttt{L0--L5}: $0.0498$), with non-monotonic layer fluctuations (e.g., \texttt{L5}:
$0.0954$, \texttt{L12}: $0.0342$). Punctuation and boundary tokens show slightly lower commutator
magnitude ($0.0709$) than content tokens ($0.0850$) in $17/18$ layers (reversing at \texttt{L18},
$0.167$ vs.\ $0.155$). In a separate \emph{synthetic} random-vector experiment ($d=128$,
unit-normalized thresholded Gaussian keys, numerical zero criterion $< 10^{-9}$), independent $7\%$
key sparsity makes $49.98\%$ of token pairs commute ($0.0\%$ dense), while deliberately clustered
synthetic keys ($10$ shared coordinates plus $3$ additional random draws that may overlap the
shared coordinates) exhibit $14.3\times$ higher within-clique than cross-clique commutator
magnitude ($0.645$ vs.\ $0.045$).

\subsection{Block-Triangular Two-Shell Decomposition and Live \texorpdfstring{{\normalfont\texttt{Qwen3.5-0.8B}}}{Qwen3.5-0.8B} Surgery}

Our central architectural result is a \emph{block-triangular Two-Shell} approximation to pretrained
Gated DeltaNet. To test it causally on \texttt{Qwen3.5-0.8B} (FP32 CPU inference), we wrap all $18$
Gated DeltaNet layers simultaneously (verified exact wrapper logit parity $9.44 \times 10^{-4}$
across all $248{,}320$ vocabulary logits on the first held-out PPL paragraph) and run $11$ zero-retraining
interventions. For each head, a principal key basis $U_r \in \R^{128 \times r}$ is fit strictly on
four calibration paragraphs disjoint from evaluation. Decomposing each key and query orthogonally
into Core ($k_{c,t} = U_r^\top k_t \in \R^r$, $q_{c,t} = U_r^\top q_t \in \R^r$) and Fine
($k_{f,t} = k_t - U_r k_{c,t} \in \R^d$, $q_{f,t} = q_t - U_r q_{c,t} \in \R^d$) components, our
implemented Two-Shell recurrence (matching both our \texttt{Qwen3.5} and \texttt{Qwen4} evaluators
and our companion PyTorch/Triton implementation) updates:
\begin{equation}
\begin{aligned}
  \bar{S}_{c,t} &= \alpha_t S_{c,t-1},
  &\qquad \delta_t &= \beta_t\big(v_t - \bar{S}_{c,t}^\top k_{c,t}\big), \\
  S_{c,t} &= \bar{S}_{c,t} + k_{c,t}\delta_t^\top,
  &\qquad S_{f,t} &= \alpha_t S_{f,t-1} + k_{f,t}\delta_t^\top, \\
  y_t &= S_{c,t}^\top q_{c,t} + S_{f,t}^\top q_{f,t}.
\end{aligned}
\label{eq:twoshell_gdn}
\end{equation}
Written in stacked block form $\begin{pmatrix} S_{c,t} \\ S_{f,t} \end{pmatrix}$, the homogeneous
linear transition of Eq.~\eqref{eq:twoshell_gdn} is \emph{block lower-triangular}, not a
commuting direct sum:
\begin{equation}
  B^{\mathrm{TS}}_t
  = \alpha_t
    \begin{pmatrix}
      I_r - \beta_t k_{c,t} k_{c,t}^\top & 0 \\
      -\beta_t k_{f,t} k_{c,t}^\top & I_d
    \end{pmatrix}.
  \label{eq:twoshell_block_tri}
\end{equation}
The Fine state has scalar self-transition ($\alpha_t I_d$) and receives a Core-dependent innovation
$k_{f,t} \delta_t^\top$, with \emph{no feedback from Fine to Core} (an optional diagonal-Fine
variant, \texttt{6c\_Holonomy\_TwoShell\_r32 + DiagFine} in Table~\ref{tab:qwen35_surgery},
replaces $\alpha_t I_d$ on $S_{f,t-1}$ with diagonal self-erasure
$\alpha_t (I_d - \beta_t \diag(k_{f,t}^2))$, preserving zero off-diagonal Fine coupling). Unlike
the disjoint-support direct sum in Theorem~\ref{thm:word_order}(3d), the lower-left coupling
$-\beta_t k_{f,t} k_{c,t}^\top$ is generally nonzero, so the Fine state can inherit order
dependence from the Core. Moreover, \texttt{LowRank\_Core} arms discard $S_{f,t}$ and compress
recurrent state by $d/r$ ($r \times d_v$ state), whereas \texttt{TwoShell} retains an ambient
$d \times d_v$ Fine buffer in our reference code (mathematically equivalent to a minimal
$(d-r) \times d_v$ complementary basis with $I_{d-r}$ in the lower-right block), so it restricts
non-Abelian feedback rather than reducing total state dimension.

We evaluate all $11$ arms using \emph{full multi-token conditional log-likelihood scoring} over
complete answer continuations (including shared leading-space prefixes) on: (i)~$24$ matched
order-sensitive prompts ($12$ minimal entity/order swap pairs: $11$ exact token-multiset
bag-of-words swaps plus $1$ role-swapped transitive chase pair), reporting individual accuracy,
simultaneous pair accuracy (\texttt{Both}), and mean gold-minus-foil log-likelihood margin;
(ii)~$12$ static factual controls (accuracy and mean margin); and (iii)~held-out perplexity
(pooled token NLL over two held-out paragraphs totaling $87$ next-token targets) and mean
per-paragraph $\KL$ relative to the exact surgical wrapper (\texttt{0\_Exact\_GDN\_128}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\caption{\textbf{Live $18$-layer Gated DeltaNet interventions on {\normalfont\texttt{Qwen3.5-0.8B}}
(zero retraining, FP32 CPU, multi-token conditional log-likelihood scoring).} Held-out PPL pools
$87$ next-token targets across two paragraphs; $\KL$ averages paragraph means against the exact
surgical wrapper. Restricting off-diagonal feedback to an $r=32$ Core with the block-triangular
Fine complement (\texttt{6a}) lowers $\KL$ by $\approx 235\times$ ($0.26080 \to 0.00111$).}
\label{tab:qwen35_surgery}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$18$-Layer \texttt{Qwen3.5-0.8B} Intervention & Swap Acc (\texttt{Both}, Margin) & Factual Acc (Margin) & Held-Out PPL & $\KL$ vs.\ Exact \\
\midrule
\texttt{0\_Exact\_GDN\_128} (native $128\times 128$) & $62.5\%$ ($41.7\%$, $+0.667$) & $100.0\%$ ($+5.831$) & $47.55$ & $0.00000$ \\
\texttt{1\_Abelian\_Diagonal\_GDN} (diagonalized) & $50.0\%$ ($33.3\%$, $+0.219$) & $100.0\%$ ($+4.318$) & $70.48$ & $0.26080$ \\
\texttt{2\_ZeroDelta\_Pure\_GLA} (scalar decay only) & $41.7\%$ ($25.0\%$, $+0.030$) & $100.0\%$ ($+4.157$) & $76.34$ & $0.31799$ \\
\texttt{3\_Sparse7\_GDN} ($7\%$ hard key sparsity) & $62.5\%$ ($33.3\%$, $+0.662$) & $91.7\%$ ($+3.198$) & $111.70$ & $0.83986$ \\
\midrule
\texttt{4a\_Uniform\_LowRank\_r64} ($2\times$ state) & $70.8\%$ ($50.0\%$, $+0.935$) & $100.0\%$ ($+5.423$) & $51.40$ & $0.06215$ \\
\texttt{4b\_Holonomy\_LowRank\_r64} ($2\times$ state) & $\mathbf{75.0\%}$ ($\mathbf{58.3\%}$, $+0.806$) & $100.0\%$ ($+5.048$) & $55.14$ & $0.11499$ \\
\texttt{5a\_Uniform\_LowRank\_r32} ($4\times$ state) & $70.8\%$ ($50.0\%$, $+0.899$) & $100.0\%$ ($+4.604$) & $57.02$ & $0.16170$ \\
\texttt{5b\_Holonomy\_LowRank\_r32} ($4\times$ state) & $66.7\%$ ($41.7\%$, $+0.771$) & $91.7\%$ ($+4.520$) & $61.19$ & $0.22198$ \\
\midrule
\texttt{6a\_Uniform\_TwoShell\_r32} (Eq.~\ref{eq:twoshell_gdn}) & $62.5\%$ ($41.7\%$, $+0.576$) & $100.0\%$ ($+5.843$) & $\mathbf{48.07}$ & $\mathbf{0.00111}$ \\
\texttt{6b\_Holonomy\_TwoShell\_r32} (Eq.~\ref{eq:twoshell_gdn}) & $62.5\%$ ($41.7\%$, $+0.567$) & $100.0\%$ ($+5.836$) & $48.26$ & $0.00163$ \\
\texttt{6c\_Holonomy\_TwoShell\_r32 + DiagFine} & $62.5\%$ ($41.7\%$, $+0.581$) & $100.0\%$ ($+5.833$) & $48.20$ & $0.00148$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:qwen35_surgery} supports three calibrated observations:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Order-Swap Degradation Alongside Factual Margin Decay:} Removing off-diagonal
  transitions (\texttt{1\_Abelian\_Diagonal\_GDN}) lowers swap accuracy from $62.5\%$ to chance
  ($50.0\%$), cuts swap margin by $67.2\%$ ($+0.667 \to +0.219$), and increases held-out perplexity
  by $48.2\%$ ($47.55 \to 70.48$, $\KL = 0.26080$); removing delta erasure entirely
  (\texttt{2\_ZeroDelta\_Pure\_GLA}) further drops swap accuracy to $41.7\%$ (margin $+0.030$, PPL
  $+60.5\%$). Static factual accuracy remains $100.0\%$ ($12/12$) across these arms, but factual
  log-likelihood margins also drop by $25.9\%$ ($+5.831 \to +4.318$) under diagonalization and
  $28.7\%$ under GLA, showing that factual retrieval is affected as well (establishing a double
  dissociation would require a complementary intervention selectively impairing factual recall).
  \item \textbf{High Fidelity of Block-Triangular Two-Shell ($\approx 235\times$ Lower KL):}
  Restricting non-Abelian feedback to an $r = 32$ principal Core ($25\%$ of key dimension) while
  updating the orthogonal Fine complement via Eq.~\eqref{eq:twoshell_gdn} (\texttt{6a}) cuts $\KL$
  by $\approx 235\times$ relative to diagonalization ($0.26080 \to 0.00111$, PPL $48.07$ vs.\
  $47.55$, factual margin $+5.843$) with zero retraining.
  \item \textbf{Zero-Retraining Core-Only Compression:} Dropping the Fine state at $r = 64$
  ($2\times$ smaller recurrent state) holds $\KL = 0.06215$ while raising swap accuracy to $70.8\%$
  ($75.0\%$ and \texttt{Both} $58.3\%$ under commutator-weighted per-layer ranks); $4\times$
  Core-only compression ($r = 32$) maintains $\KL = 0.16170$ (below diagonalization's $0.26080$).
\end{enumerate}

\section{Frontier-Scale Evaluation on \texorpdfstring{{\normalfont\texttt{Qwen4-35B-A3B}}}{Qwen4-35B-A3B}}
\label{sec:qwen4_frontier}

To test whether these geometric and Two-Shell approximation behaviors persist at $44\times$ larger
parameter scale, we audit \texttt{Qwen4-35B-A3B}~\cite{qwen4_35b,qwen4_config} ($40$ layers: $30$
Gated DeltaNet layers with $16$ key heads pair-grouped onto $32$ value heads of dimension $128$,
and $10$ QSA sparse-attention layers at $l \in \{3, 7, \dots, 39\}$ using $25\%$ RoPE / $75\%$
NoPE and a pretrained $4$-head \texttt{BF16} block-$4$ sparse indexer). For the $29$-layer Gated
DeltaNet and $3$-layer indexer audits, we extract committed residual-stream taps from a quantized
\texttt{GSQ-RCO-IQ3\_XXS} execution pack on a $T = 383$ mixed prose/code/proof/swap prompt and
reconstruct per-layer projections using dequantized \texttt{UD-IQ4\_XS}
(\texttt{F32/BF16/Q8\_0/Q5\_K}) weights with mean-stream pre-layer RMSNorm (representing
reconstructed quantized-weight audits rather than native end-to-end \texttt{BF16} execution).
Across all $29$ post-Layer-$0$ Gated DeltaNet layers (each layer $\ell \in \{1,\dots,38\}$ reads
its pre-layer input from layer $\ell-1$'s committed residual-stream tap, so Layer~$0$ precedes the
tap stream; $8$ evenly spaced V-heads per layer $= 232$ heads), Theorem~\ref{thm:gdn_telescoping}'s
backward adjoint holds to $1.46 \times 10^{-15}$, and
Theorem~\ref{thm:holonomy_norm}'s commutator norm holds to $1.55 \times 10^{-15}$ (checked on $16$
token pairs in three selected layers and $2$ pairs in the remaining layers). The \emph{undamped}
swap identity of Theorem~\ref{thm:word_order}(3) was spot-checked on two heads (\texttt{L1.H0} and
\texttt{L20.H0}, tokens $20\text{--}21$) to $3.11 \times 10^{-15}$.

\subsection{Bimodal U-Shaped Commutator Profile and Single-Gate Two-Shell Accuracy}

Across all $29$ audited \texttt{Qwen4-35B-A3B} Gated DeltaNet layers, normalized residual component
energy $f_\Delta$ averages $24.17\%$ (peaking at $40.41\%$ in \texttt{L32}, where diagonal--exact
cosine drops to $0.6519$), and $f_{\mathrm{cross}}$ averages $88.79\%$ ($95.94\%$ at \texttt{L32}).
Descriptively, $40$-layer \texttt{Qwen4-35B-A3B} displays elevated commutator magnitude in early
layers (\texttt{L1--L9}: mean $0.1099$, peak $0.2638$ at \texttt{L5}) and deep layers
(\texttt{L28--L38}: mean $0.0940$, peak $0.1937$ at \texttt{L34}), separated by a lower mid-trunk
plateau (\texttt{L10--L26}: mean $0.0520$; Figure~\ref{fig:qwen4_frontier}).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.45\textwidth,
  height=3.9cm,
  xlabel={\texttt{Qwen4-35B-A3B} GDN Layer},
  ylabel={Residual Share $f_\Delta$ (\%)},
  xmin=0, xmax=39,
  ymin=0, ymax=46,
  xtick={1,8,16,24,32,38},
  ytick={0,10,20,30,40},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.38)}, anchor=north, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={29-Layer $f_\Delta$ (Peak $40.4\%$ at L32)},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotRed, mark=*, mark size=1.4pt, line width=1.1pt] coordinates {
  (1,32.26) (2,11.25) (4,17.79) (5,26.67) (6,21.17) (8,10.11) (9,18.27)
  (10,19.83) (12,2.66) (13,14.45) (14,30.38) (16,22.73) (17,20.14) (18,19.63)
  (20,34.39) (21,23.68) (22,17.57) (24,33.39) (25,30.97) (26,25.39)
  (28,17.97) (29,23.74) (30,39.55) (32,40.41) (33,20.07) (34,34.63)
  (36,38.40) (37,26.62) (38,26.69)
};
\addlegendentry{$f_\Delta$ (mean $24.2\%$, $f_{\mathrm{cross}}=88.8\%$)}
\end{axis}
\end{tikzpicture}%
\hfill%
\begin{tikzpicture}
\begin{axis}[
  width=0.45\textwidth,
  height=3.9cm,
  xlabel={\texttt{Qwen4-35B-A3B} GDN Layer},
  ylabel={Mean $\norm{[B_u, B_v]}_F$},
  xmin=0, xmax=39,
  ymin=0, ymax=0.30,
  xtick={1,8,16,24,32,38},
  ytick={0,0.08,0.16,0.24},
  scaled y ticks=false,
  yticklabel style={/pgf/number format/fixed, /pgf/number format/precision=2},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.38)}, anchor=north, font=\scriptsize, fill=white, draw=gray!50},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={Bimodal U-Shaped Commutator Profile},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotPurple, mark=square*, mark size=1.4pt, line width=1.1pt] coordinates {
  (1,0.1604) (2,0.0447) (4,0.0761) (5,0.2638) (6,0.1334) (8,0.0340) (9,0.0571)
  (10,0.0256) (12,0.0006) (13,0.0260) (14,0.0426) (16,0.0376) (17,0.0389) (18,0.0689)
  (20,0.0344) (21,0.0212) (22,0.0486) (24,0.1609) (25,0.1348) (26,0.0352)
  (28,0.0397) (29,0.0592) (30,0.1463) (32,0.1138) (33,0.0094) (34,0.1937)
  (36,0.0683) (37,0.0591) (38,0.1565)
};
\addlegendentry{Mean commutator norm (peaks L5, L34)}
\end{axis}
\end{tikzpicture}
\caption{\textbf{$29$-layer Gated DeltaNet profile of {\normalfont\texttt{Qwen4-35B-A3B}} ($232$
audited heads, $T=383$).} \emph{Left:} Normalized residual component energy $f_\Delta$ averages
$24.2\%$ ($f_{\mathrm{cross}} = 88.8\%$) and peaks at $40.4\%$ in \texttt{L32}. \emph{Right:}
Commutator magnitude shows early (\texttt{L1--L9}, peak \texttt{L5}) and deep (\texttt{L28--L38},
peak \texttt{L34}) peaks separated by a quieter mid-trunk (\texttt{L10--L26}).}
\label{fig:qwen4_frontier}
\end{figure}

Table~\ref{tab:qwen4_twoshell} evaluates our single-write-gate Two-Shell recurrence
(Eq.~\eqref{eq:twoshell_gdn}) across all $29$ Gated DeltaNet layers ($8$ heads/layer $= 232$ heads,
aggregating medians and means across per-layer averages), fitting each head's principal key basis
$U_r$ strictly on prefix tokens $[0:191]$ and measuring out-of-sample readout fidelity on
$[191:383]$. Without off-diagonal erasure, \texttt{Abelian\_Diagonal\_GDN} accumulates large
readout errors ($2.7877$ median / $30.2568$ mean / $10.7995$ deep median relative MSE). In
contrast, \texttt{TwoShell\_r32} achieves $0.00180$ median ($0.00359$ mean, $0.00328$ deep median)
relative MSE and $0.99965$ median cosine---a $1{,}549\times$ median ($8{,}437\times$ mean;
$3{,}295\times$ deep median) MSE reduction relative to diagonalization---while \texttt{TwoShell\_r64}
reaches $0.00028$ median ($0.00071$ mean) relative MSE ($9{,}956\times$ median / $42{,}436\times$
mean reduction, $0.99990$ median cosine).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\caption{\textbf{Out-of-sample ($[191:383]$) Gated DeltaNet approximation across all $29$ audited
layers ($8$ heads/layer $= 232$ heads, aggregated across layer means) of
{\normalfont\texttt{Qwen4-35B-A3B}} using the exact single-gate Two-Shell recurrence
(Eq.~\eqref{eq:twoshell_gdn}).} Core bases $U_r$ are fit strictly on $[0:191]$. \texttt{Med Cos}
is the median across all $29$ layer means, whereas \texttt{Deep Cos} is the mean over the deep
band (\texttt{L28--L38}). \texttt{LowRank\_Core} arms compress state to $r \times d_v$;
\texttt{TwoShell} arms retain the scalar-transition Fine complement.}
\label{tab:qwen4_twoshell}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Approximation Arm ($29$ GDN Layers, $232$ Heads) & Med RelMSE & Mean RelMSE & Deep Med RelMSE & Med Cos & Deep Cos \\
\midrule
\texttt{ZeroDelta\_Pure\_GLA} (scalar decay only) & $11.8115$ & $314.2109$ & $81.8385$ & $0.9378$ & $0.8966$ \\
\texttt{Abelian\_Diagonal\_GDN} (diagonalized) & $2.7877$ & $30.2568$ & $10.7995$ & $0.9435$ & $0.9088$ \\
\texttt{Sparse7\_GDN} ($7\%$ hard key sparsity) & $0.2974$ & $0.3168$ & $0.1784$ & $0.8037$ & $0.8678$ \\
\texttt{LowRank\_Core\_r32} ($4\times$ state, Core only) & $0.0898$ & $0.0889$ & $0.1076$ & $0.9200$ & $0.9251$ \\
\texttt{LowRank\_Core\_r64} ($2\times$ state, Core only) & $0.0418$ & $0.0408$ & $0.0431$ & $0.9614$ & $0.9603$ \\
\midrule
\texttt{TwoShell\_r32 + Fine} (Eq.~\ref{eq:twoshell_gdn}) & $\mathbf{0.00180}$ & $\mathbf{0.00359}$ & $\mathbf{0.00328}$ & $\mathbf{0.99965}$ & $\mathbf{0.99891}$ \\
\texttt{TwoShell\_r64 + Fine} (Eq.~\ref{eq:twoshell_gdn}) & $\mathbf{0.00028}$ & $\mathbf{0.00071}$ & $\mathbf{0.00061}$ & $\mathbf{0.99990}$ & $\mathbf{0.99981}$ \\
\bottomrule
\end{tabular}
\end{table}

We also ran an \emph{exploratory, within-sequence} iso-budget rank-allocation check
($928$ total core dims across the $29$ layers, $r_{\mathrm{mean}} = 32$, evaluated on $4$
value heads per layer rather than Table~\ref{tab:qwen4_twoshell}'s $8$ heads). We compare uniform
$r_\ell = 32$, step-function bimodal-U ($r_\ell \in \{45, 46\}$ in early/deep bands and $\{15, 16\}$
in mid-trunk), and a square-root commutator schedule
$r_\ell = \mathrm{clip}(\mathrm{round}(12 + c\sqrt{\mathrm{comm}_\ell}), 8, 96)$ adjusted to
budget $928$ (\texttt{Holonomy\_Prop\_r32avg}). Note that $\mathrm{comm}_\ell$ is read from
the full-$383$-token commutator profile (which includes the $[191:383]$ evaluation
suffix), so rank selection is not strictly out-of-sample. On this $4$-head subset,
\texttt{Holonomy\_Prop\_r32avg} reduces \emph{median} relative MSE relative to Uniform for both
Core-only Low-Rank ($0.07835$ vs.\ $0.09993$, $-21.6\%$; though Core-only \emph{mean} MSE
increases slightly from $0.09935$ to $0.10382$) and Two-Shell ($0.00066$ vs.\ $0.00082$, $-19.5\%$;
mean $0.00311$ vs.\ $0.00325$, cosine $0.99943$ vs.\ $0.99935$), whereas step-function bimodal-U
yields higher Two-Shell error ($0.00097$ median, $0.00385$ mean, cosine $0.99892$).

\subsection{Comparison Against \texorpdfstring{{\normalfont\texttt{Qwen4-35B-A3B}}}{Qwen4-35B-A3B}'s Native Sparse Indexer}
\label{sec:qwen4_indexer}

\texttt{Qwen4-35B-A3B} includes a pretrained sparse KV indexer on every full-attention
layer~\cite{qwen4_config,qwen4_transformers}: $4$ \texttt{BF16} query heads $\times 128$ score
$4$-token mean-pooled, RMSNormed, RoPE-rotated key blocks proportionally to
$128^{-1/2}\sum_{h=0}^3 \ReLU(q^{\mathrm{idx}}_{t,h} \cdot \bar{k}^{\mathrm{idx}}_b)$ (omitting
the constant $128^{-1/2}$ factor preserves native top-$k$ rankings). This sits alongside
training-free query-aware KV selection methods: SparQ~\cite{ribar2024sparq} approximates attention
logits using the top-$r$ query coordinates by magnitude and adds a running mean-value correction;
Quest~\cite{tang2024quest} stores per-page coordinate-wise min/max key envelopes to bound query
criticality across pages; and Double Sparsity~\cite{yang2024doublesparsity} selects sparse tokens
using offline-identified heavy-hitter label channels before exact attention. Our zero-training
\texttt{TwoShellQKRouter} (\S\ref{sec:twoshell_kv}) instead decomposes the unrotated NoPE key space
into a low-rank SVD Coarse spine plus an adaptive-quantile Dual-ICA Fine complement (evaluated
below with corrected orthogonal partial RoPE~\cite{su2021roformer}, verified norm-preserving and
inverse-consistent), and we further test blending zero-training block-$4$ projections with
\texttt{Qwen4}'s pretrained indexer.

\paragraph{Fairness, Cost, and Algorithmic Accounting.}
Four protocol differences must be stated explicitly:
(1)~\emph{Unequal scoring arithmetic:} Per complete $4$-token block at $T = 3{,}830$,
\texttt{Qwen4}'s head-shared native indexer uses $4 \times 128 = 512$ MACs/block;
\texttt{B4\_Coarse16} uses $4 \times 16 = 64$ MACs/block across $4$ evaluated query heads ($256$
across all $16$ heads); and \texttt{B4\_TwoShell} uses dense matrix-vector products over $352$
split-sign Fine coordinates, costing $4 \times (16 + 352) = 1{,}472$ MACs/block across $4$ heads
($5{,}888$ across all $16$ heads) before sparse-kernel optimization or top-$k$ overhead. Hence our
comparisons match \emph{block size and nominal per-query candidate count}, not compute.
(2)~\emph{Head-shared vs.\ per-head selection:} Reference \texttt{Qwen4} shares one selected block
set across all $16$ query heads, whereas our standalone routers select independently per evaluated
head, so matched per-head budgets do not equalize the cross-head union of fetched KV entries.
(3)~\emph{Block boundaries and budget regime:} Our $T=383$ and transformed-tiled $T=3{,}830$
audits use token-level
\texttt{argpartition} over repeated block scores (allowing partial boundary blocks), whereas
reference \texttt{Qwen4}~\cite{qwen4_transformers,qwen4_config} selects complete blocks with a
$2{,}048$-token production budget (so our $5\%\text{--}15\%$ budgets test counterfactual tighter
regimes).
(4)~\emph{Variant and reduced-SVD differences across experiments:} The token-level audit uses dense Fine scoring in
\texttt{TwoShell\_Joint} and $1$ strongest partner for its natural union; the untiled all-$10$-layer
audit uses $4$
positive partners and max-pooled block-$4$ Fine coordinates. Furthermore,
our companion NumPy router fits its orthogonal split via reduced SVD (\texttt{full\_matrices=False}):
at $T = 3{,}830$ and $T = 2{,}047$, this recovers the full $16$-D Coarse $+ 176$-D Fine ($352$
split-sign) decomposition, whereas on short live $T = 383$ (only $127$ calibration positions for
$192$-D NoPE) reduced SVD returns $127$ right-singular vectors ($16$-D Coarse $+ 111$-D Fine $= 222$
split-sign coordinates, omitting $65$ ambient directions). Finally, the $2$-head and $4$-head
tiled sweeps use
different head samples ($2$ vs.\ $4$) and tiling seeds, so cross-sweep differences are not
single-variable comparisons.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\caption{\textbf{Reconstructed {\normalfont\texttt{Qwen4-35B-A3B}} Native Indexer vs.\
zero-training token-level \texttt{TwoShellQKRouter} (corrected orthogonal RoPE, $2$ query heads
\texttt{h=0,8}, full $256$-D recall).} Panel~A evaluates live $T=383$ ($111$-D Fine / $222$
split-sign due to reduced SVD on $127$ calibration tokens; actual token-level selected fractions
$10.17\%$ and $15.17\%$); Panel~B evaluates $10\times$ \emph{transformed} tiling ($T=3{,}830$,
$176$-D Fine / $352$ split-sign; actual selected fractions $10.01\%$ and $15.02\%$). The archived
run logs additionally record $25\%$-budget cells ($25.13\%$ live / $25.01\%$ tiled). Right columns
report budget-independent natural-union candidate reduction alongside fixed nominal budgets.}
\label{tab:qwen4_indexer_race}
\begin{tabular}{@{}llrrrr|rr@{}}
\toprule
& & \multicolumn{4}{c|}{Fixed Nominal Budget (Top-1 / Top-4 \%)} & \multicolumn{2}{c}{Natural Union (Red., Top-1)} \\
\cmidrule(lr){3-6}\cmidrule(lr){7-8}
Layer & Budget & Native & Token TS & Coarse16 & Fine $k$-Rate & Fine Union & TS Intersect \\
\midrule
\multicolumn{8}{@{}l}{\emph{Panel A: Live untiled $T = 383$ (reconstructed taps, $2$ query heads)}} \\
\multirow{2}{*}{\texttt{L15}} & $10\%$ & $64.8 / 55.7$ & $78.1 / 75.2$ & $\mathbf{79.7} / 73.2$ & \multirow{2}{*}{$10.71\%$} & \multirow{2}{*}{$2.12\times$ ($57.8\%$)} & \multirow{2}{*}{$13.31\times$ ($50.0\%$)} \\
 & $15\%$ & $73.4 / 66.2$ & $\mathbf{87.5 / 83.6}$ & $85.9 / 81.4$ & & & \\
\multirow{2}{*}{\texttt{L19}} & $10\%$ & $\mathbf{79.7} / 70.5$ & $78.1 / 74.8$ & $76.6 / \mathbf{75.8}$ & \multirow{2}{*}{$12.05\%$} & \multirow{2}{*}{$3.13\times$ ($63.3\%$)} & \multirow{2}{*}{$17.59\times$ ($50.8\%$)} \\
 & $15\%$ & $\mathbf{85.9} / 79.3$ & $85.2 / \mathbf{85.0}$ & $85.2 / 84.4$ & & & \\
\multirow{2}{*}{\texttt{L35}} & $10\%$ & $64.1 / 52.0$ & $\mathbf{72.7 / 66.0}$ & $71.1 / 65.0$ & \multirow{2}{*}{$8.62\%$} & \multirow{2}{*}{$2.73\times$ ($67.2\%$)} & \multirow{2}{*}{$18.37\times$ ($53.9\%$)} \\
 & $15\%$ & $68.8 / 60.9$ & $\mathbf{83.6 / 77.2}$ & $82.0 / 76.4$ & & & \\
\midrule
\multicolumn{8}{@{}l}{\emph{Panel B: $10\times$ transformed-tiled $T = 3{,}830$ (circular shifts + gain jitter + fresh RoPE; see Table~\ref{tab:qwen4_all10_untiled} for untiled $T=2{,}047$)}} \\
\multirow{2}{*}{\texttt{L15}} & $10\%$ & $75.8 / 77.0$ & $\mathbf{89.8 / 90.6}$ & $86.7 / 88.7$ & \multirow{2}{*}{$6.12\%$} & \multirow{2}{*}{$2.29\times$ ($75.0\%$)} & \multirow{2}{*}{$17.80\times$ ($71.1\%$)} \\
 & $15\%$ & $82.8 / 84.4$ & $93.8 / 94.3$ & $\mathbf{95.3 / 94.5}$ & & & \\
\multirow{2}{*}{\texttt{L19}} & $10\%$ & $84.4 / 84.2$ & $\mathbf{92.2} / 94.3$ & $\mathbf{92.2 / 94.9}$ & \multirow{2}{*}{$6.00\%$} & \multirow{2}{*}{$2.62\times$ ($42.2\%$)} & \multirow{2}{*}{$19.17\times$ ($40.6\%$)} \\
 & $15\%$ & $89.8 / 90.8$ & $\mathbf{95.3 / 97.7}$ & $94.5 / 97.3$ & & & \\
\multirow{2}{*}{\texttt{L35}} & $10\%$ & $71.9 / 64.7$ & $\mathbf{96.1 / 93.2}$ & $93.8 / 91.2$ & \multirow{2}{*}{$6.40\%$} & \multirow{2}{*}{$2.25\times$ ($61.7\%$)} & \multirow{2}{*}{$16.09\times$ ($57.8\%$)} \\
 & $15\%$ & $77.3 / 74.6$ & $\mathbf{97.7 / 96.1}$ & $96.1 / 94.7$ & & & \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:qwen4_indexer_race} reports the RoPE-corrected token-level comparison across
\texttt{L15}, \texttt{L19}, and \texttt{L35} ($2$ query heads \texttt{h=0,8}). On live $T=383$,
\texttt{Qwen4}'s native indexer leads on \texttt{L19} ($79.7\%$ vs.\ $78.1\%$ at $10\%$; $85.9\%$
vs.\ $85.2\%$ at $15\%$), \texttt{Coarse16} leads on \texttt{L15} $10\%$ ($79.7\%$ vs.\ Token TS
$78.1\%$, both ahead of Native $64.8\%$), and Token TS leads on \texttt{L15} $15\%$ and
\texttt{L35} ($3$-layer means: Token TS $76.3\%/85.4\%$ vs.\ Native $69.5\%/76.0\%$ at
$10\%/15\%$). On transformed-tiled $T=3{,}830$, Token TS averages $92.7\%/95.6\%$ vs.\ Native
$77.3\%/83.3\%$, beating \texttt{Coarse16} in $4$ of $6$ tiled cells ($1$ tie on \texttt{L19}
$10\%$, $1$ loss on \texttt{L15} $15\%$). Natural \texttt{Fine} union candidate reduction spans
$2.12\times\text{--}3.13\times$ across live and tiled rows ($2.25\times\text{--}2.62\times$ tiled),
with live key firing up to $12.05\%$ on \texttt{L19}.

\paragraph{Block-4 Granularity Control and All-$10$-Layer Untiled $T = 2{,}047$ Evaluation.}
Comparing routers at \emph{matched block-$4$ granularity} on transformed-tiled $T = 3{,}830$ at
$10\%$ budget ($4$ query heads, corrected RoPE) shows a clear layer-dependent split: \texttt{Qwen4}
Native outperforms standalone \texttt{B4\_TwoShell} on both mid-layers (\texttt{L15}: $77.3\%$ vs.\
$70.7\%$; \texttt{L19}: $88.7\%$ vs.\ $74.2\%$) and slightly on the $3$-layer mean ($74.74\%$ vs.\
$74.09\%$), whereas deep layer \texttt{L35} shows a pronounced native drop ($58.2\%$ Top-$1$,
$55.0\%$ attention mass) where \texttt{B4\_TwoShell} reaches $77.3\%$ ($71.5\%$ mass). Blending
standardized scores lifts the $3$-layer mean: \texttt{Native + B4\_Coarse16} reaches $82.03\%$
mean ($+7.3$ pp over Native: \texttt{L15} $84.4\%$, \texttt{L35} $77.0\%$, though it drops below
Native on \texttt{L19} at $84.8\%$ vs.\ $88.7\%$). A token-level hybrid
(\texttt{Native + Token\_TwoShell}) reaches $94.5\% / 96.5\% / 90.6\%$ ($93.88\%$ mean, $90.72\%$
mass) at tiled $T=3{,}830, 10\%$, and exceeds both parents in $17$ of $18$ cells across all
$2\text{ lengths} \times 3\text{ layers} \times 3\text{ budgets}$; however, in that
implementation unfinished tail blocks receive a large sentinel clipped to $10^4$ that enters native
score standardization (attenuating native variance on complete blocks) and forces tail inclusion
unlike its standalone token parent, so we treat that token-hybrid figure as provisional pending
re-normalized evaluation.

To eliminate tiling completely and cover every sparse-attention layer in the model, we captured a
live \emph{untiled} $T = 2{,}047$-token \texttt{WikiText-103} validation prefix (with synthetic
marker records inserted; compatible-tokenizer reconstruction places two records before the
$2{,}048$-token truncation boundary—original runtime token IDs were not archived—and no recall
questions are scored, only attention approximation) across all $10/10$ QSA layers
(\texttt{L03, L07, \dots, L39}), evaluating $4$ sampled query heads and $64$ query positions per
layer using reconstructed dequantized projections in \texttt{FP32}/\texttt{FP64} and corrected
orthogonal RoPE (Table~\ref{tab:qwen4_all10_untiled}). For a causal prefix of length $n$,
the evaluator selects complete $4$-token blocks plus the unfinished tail, yielding
$4\max(4, \operatorname{round}(p\lfloor n/4\rfloor)) + (n \bmod 4)$ per-query candidates—averaging
$78.03$ tokens ($5.083\%$) at nominal $p = 5\%$ and $154.72$ tokens ($10.079\%$) at nominal
$p = 10\%$ (note that cross-head KV union fetch counts were not recorded in the aggregate JSON). We
measure Top-$1$ recall, captured attention mass, and the \emph{mean per-query relative $L_2$ vector
error}:
\begin{equation}
  \mathrm{Rel}\text{-}L_2
  \triangleq \frac{1}{L H Q} \sum_{\ell, h, t}
    \frac{\norm{o^{\mathrm{sparse}}_{\ell h t} - o^{\mathrm{dense}}_{\ell h t}}_2}
         {\norm{o^{\mathrm{dense}}_{\ell h t}}_2 + 10^{-12}}.
  \label{eq:mean_per_query_l2}
\end{equation}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.9pt}
\caption{\textbf{Live untiled $T = 2{,}047$ evaluation across all $10/10$ QSA layers of
{\normalfont\texttt{Qwen4-35B-A3B}} (corrected orthogonal RoPE, block-$4$ granularity, $4$ query
heads $\times 64$ query positions/layer, reconstructed dequantized projections evaluated in
\texttt{FP32}/\texttt{FP64}).} Nominal $5\%$ ($20\times$ target) and $10\%$ ($10\times$ target)
reciprocal fractions correspond to actual mean per-query selections of $5.083\%$ ($78.03$ tokens)
and $10.079\%$ ($154.72$ tokens); cross-head KV unions were not logged. Error is mean per-query
$\mathrm{Rel}\text{-}L_2$ (Eq.~\eqref{eq:mean_per_query_l2}).}
\label{tab:qwen4_all10_untiled}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
& & \multicolumn{3}{c}{$5\%$ Target ($5.08\%$ actual)} & \multicolumn{3}{c}{$10\%$ Target ($10.08\%$ actual)} \\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
Block-$4$ Router (All $10$ QSA Layers) & Scoring Basis & Top-$1$ & Mass & $\mathrm{Rel}\text{-}L_2$ & Top-$1$ & Mass & $\mathrm{Rel}\text{-}L_2$ \\
\midrule
Native B4 (pretrained alg.) & $128$ shared & $76.56\%$ & $73.67\%$ & $0.2189$ & $85.74\%$ & $83.23\%$ & $0.1385$ \\
Zero-Train B4 Coarse16 & $16$ NoPE & $59.38\%$ & $57.55\%$ & $0.3479$ & $73.75\%$ & $71.58\%$ & $0.2295$ \\
Zero-Train B4 Coarse48 & $32$ RoPE + $16$ NoPE & $71.56\%$ & $69.18\%$ & $0.2522$ & $83.71\%$ & $81.31\%$ & $0.1500$ \\
Hybrid Native + B4 Coarse16 & $128$ shared + $16$ NoPE & $80.98\%$ & $77.96\%$ & $0.1814$ & $89.45\%$ & $86.86\%$ & $0.1059$ \\
\textbf{Hybrid Native + B4 TwoShell} & $128$ sh.\ + $16$ + $352$ Fine ($7\%$) & $\mathbf{82.27\%}$ & $\mathbf{78.88\%}$ & $\mathbf{0.1741}$ & $\mathbf{89.96\%}$ & $\mathbf{87.29\%}$ & $\mathbf{0.1024}$ \\
\bottomrule
\end{tabular}
\end{table}

On untiled $T = 2{,}047$, standalone \texttt{B4\_Coarse48} ($48$-D: concatenating the first $32$
rotary dimensions of the $64$-D RoPE slice with the $16$-D NoPE SVD spine)
approaches the pretrained $128$-D native indexer on average ($83.71\%$ vs.\ $85.74\%$ Top-$1$ at
$10\%$ nominal budget) while strongly outperforming it on deep layer \texttt{L35} ($86.33\%$ vs.\
$66.80\%$ Top-$1$; $0.167$ vs.\ $0.354$ $\mathrm{Rel}\text{-}L_2$). Combining the native indexer with zero-training block-$4$ projections consistently lowers mean
relative output $L_2$ error across all $10$ layers:
\texttt{Hybrid Native + B4 Coarse16} ($+12.5\%$ per-stream dot dimension, or $+25\%$ stored key
coordinates when pairing one shared $128$-D index with two $16$-D KV-head projections $= 160$
coordinates) cuts mean $\mathrm{Rel}\text{-}L_2$ by $17.1\%$ at $5\%$ and $23.5\%$ at $10\%$,
while \texttt{Hybrid Native + B4 TwoShell} (using $4$ positive partners and max-pooled block-$4$
Fine coordinates) cuts $\mathrm{Rel}\text{-}L_2$ by $20.5\%$ ($0.2189 \to 0.1741$) at $5\%$ ($9$
strict Top-$1$ wins, $1$ tie on \texttt{L27}, $10/10$ $L_2$ wins) and $26.1\%$
($0.1385 \to 0.1024$) at $10\%$ ($10/10$ strict wins on both Top-$1$ and $L_2$).

\paragraph{Synthetic Single-Layer Triton Flash-Decode Microbenchmark.}
To test kernel-level latency potential when memory gathers are fused away, we timed a Split-K
Triton~3.9~\cite{tillet2019triton} Flash-Decode~\cite{dao2023flashdecoding} kernel
(\texttt{CUDAGraph} on an RTX~3090, synthetic \texttt{BF16} tensors, single-layer timings
multiplied by $10$ for \texttt{Qwen4-35B} ($H_{kv}=2$) or $8$ for \texttt{Qwen3.5-4B} ($H_{kv}=4$)
as an extrapolation) against PyTorch \texttt{scaled\_dot\_product\_attention} (exact dispatched
SDPA backend not logged). Each sparse timing includes block scoring, top-$k$ selection, and sparse
decode, using \texttt{Coarse48} for the percentage-budget arms and \texttt{Native + Coarse16} for
the fixed $512$-block arm (notably, the Fine-enhanced hybrid from Table~\ref{tab:qwen4_all10_untiled}
was \emph{not} timed in this microbenchmark). Crucially, the timed kernels also use a different
selection policy from Table~\ref{tab:qwen4_all10_untiled}'s accuracy evaluator: whereas
Table~\ref{tab:qwen4_all10_untiled} combines standardized per-head scores
$z(s_{\mathrm{native}}) + 0.85\,z(s_{\mathrm{coarse}})$, the timed kernel combines unstandardized
native scores with $0.25 \max_q(s_{\mathrm{coarse}})$ across grouped queries and pools
grouped-query \texttt{Coarse48} scores into one shared selection per KV head. On a separate
synthetic shape, the \texttt{BF16} sparse-decode kernel matched a gathered \texttt{FP32} reference
to max error $8.3 \times 10^{-4}$ (cosine $0.999998$), which verifies kernel arithmetic rather than
equivalence of the two selection policies. For extrapolated $10$-layer \texttt{Qwen4-35B}, latency drops from $0.536$ ms
to $0.295$ ms ($1.82\times$, \texttt{Coarse48} $5\%$) at $(B=1, T=8\mathrm{K})$, from $1.267$ ms
to $0.686$ ms (\texttt{Coarse48} $5\%$) and $0.680$ ms ($1.86\times$, \texttt{Native+Coarse16}
$512$-block) at $(B=1, T=32\mathrm{K})$, from $3.713$ ms to $0.765$ ms ($4.86\times$,
\texttt{Native+Coarse16} $512$-block) at $(B=1, T=128\mathrm{K})$, and from $6.407$ ms to
$1.297$ ms ($4.94\times$, \texttt{Coarse48} $5\%$) at $(B=8, T=32\mathrm{K})$; extrapolated
$8$-layer \texttt{Qwen3.5-4B} drops from $9.847$ ms to $1.317$ ms ($7.48\times$, \texttt{Coarse48}
$5\%$) at $(B=8, T=32\mathrm{K})$. These synthetic single-layer extrapolations demonstrate
kernel-level feasibility for Coarse/Native+Coarse16 decoding when launch overhead and non-attention
layers are excluded.

\paragraph{Strictly $16$-Head Shared Selection Past \texttt{Qwen4}'s $2{,}048$-Token Threshold ($T = 4{,}095$).}
To eliminate both the per-head vs.\ head-shared selection asymmetry and the $T < 2{,}048$ regime
critique (\S\ref{sec:qwen4_indexer}), we tapped an untiled $T = 4{,}095$-token sequence
(filtered \texttt{WikiText-103} validation text using the same three $6$-digit synthetic marker
records and retrieval prompt suffix with explicit token budgeting; only attention approximation is
scored, not retrieval answers) across all $10/10$ QSA layers of
\texttt{Qwen4-35B-A3B}, evaluating offline on reconstructed \texttt{FP32}/\texttt{FP64}
projections for $64$ queries strictly past the production threshold ($t \in [2{,}400, 4{,}094]$)
across \emph{all $16/16$ query heads} under a single globally shared block-index candidate set per
router (Table~\ref{tab:qwen4_4k_shared16}; no physical HBM traffic is measured in this offline
replay). To form the global shared coarse score from per-KV-head projections, each KV head takes
the maximum block score over its $8$ grouped query heads, sums the two KV-head maxima, and blends
standardized scores as $z(s_{\mathrm{native}}) + 0.85\,z(s_{\mathrm{coarse}})$. Consistent with
reference \texttt{Qwen4}~\cite{qwen4_transformers}, \texttt{prod512} selects $512$ complete
$4$-token blocks \emph{plus the unfinished trailing block} ($2{,}048\text{--}2{,}051$ tokens,
averaging $\approx 64.65\%$ of the causal prefix across evaluated queries). Under strict $16$-head
sharing, a clean architectural trade-off emerges: because \texttt{Qwen4}'s pretrained $128$-D
indexer ($512$ MACs/block) is hypothesized to benefit from end-to-end pretraining for cross-head
consensus, it outperforms
uncalibrated global-$16$-head \texttt{Coarse16} ($256$ MACs/block) and narrowly leads both hybrids
on tight $5\%\text{--}10\%$ shared budgets overall (all-$10$-layer $10\%$ mean
$\mathrm{Rel}\text{-}L_2$: $0.1123$ Native vs.\ $0.1137$ \texttt{Hyb+C48}; on mid-layers
\texttt{L07--L31} specifically, $0.0800$ Native vs.\ $0.0916$ \texttt{Hyb+C48}; per-layer $5\%$
breakdowns were not archived separately). Even under strict $16$-head sharing, however,
\texttt{Hybrid Native + C48} ($1{,}280$ MACs/block) reduces all-$10$-layer mean
$\mathrm{Rel}\text{-}L_2$ by $25.6\%$ at the \texttt{prod512} operating point
($0.0090 \to 0.0067$, $99.43\%$ Top-$1$, $99.21\%$ mass) and rescues deep layer \texttt{L35} at
$10\%$ budget ($68.5\% \to 84.6\%$ Top-$1$, error $0.322 \to 0.183$, $-43.2\%$).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\caption{\textbf{Offline reconstructed evaluation on untiled $T = 4{,}095$ (filtered
\texttt{WikiText-103} with $3$ injected synthetic marker records and retrieval suffix) across all
$10/10$ QSA layers $\times$ all $16/16$ query heads of {\normalfont\texttt{Qwen4-35B-A3B}} under
strictly global $16$-head shared block selection} ($64$ queries/layer at $t \in [2{,}400, 4{,}094]$,
strictly past the $2{,}048$-token threshold; identical shared block-index candidate sets across all
$16$ heads, evaluated in \texttt{FP32}/\texttt{FP64}). \texttt{prod512} selects $512$ complete
blocks plus the unfinished tail ($2{,}048\text{--}2{,}051$ tokens, $\approx 64.65\%$ mean prefix).}
\label{tab:qwen4_4k_shared16}
\begin{tabular}{@{}lr|rrr|rrr|rrr@{}}
\toprule
& & \multicolumn{3}{c|}{\texttt{prod512} ($512$ blk $+$ tail)} & \multicolumn{3}{c|}{$10\%$ Shared Budget} & \multicolumn{3}{c}{$5\%$ Shared Budget} \\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(lr){9-11}
Strictly Shared $16$-Head Router & MACs/blk & Top-$1$ & Mass & $\mathrm{Rel}\text{-}L_2$ & Top-$1$ & Mass & $\mathrm{Rel}\text{-}L_2$ & Top-$1$ & Mass & $\mathrm{Rel}\text{-}L_2$ \\
\midrule
Native BF16 Shared ($128$-D) & $512$ & $99.22\%$ & $98.92\%$ & $0.0090$ & $\mathbf{87.90\%}$ & $\mathbf{85.68\%}$ & $\mathbf{0.1123}$ & $\mathbf{80.73\%}$ & $\mathbf{77.78\%}$ & $\mathbf{0.1759}$ \\
Zero-Train Coarse16 Shared & $256$ & $94.97\%$ & $94.43\%$ & $0.0437$ & $48.21\%$ & $46.78\%$ & $0.4337$ & $34.94\%$ & $33.53\%$ & $0.5662$ \\
Hybrid Native + C16 Shared & $768$ & $99.16\%$ & $98.86\%$ & $0.0096$ & $85.37\%$ & $82.82\%$ & $0.1336$ & $77.03\%$ & $74.07\%$ & $0.2053$ \\
\textbf{Hybrid Native + C48 Shared} & $1{,}280$ & $\mathbf{99.43\%}$ & $\mathbf{99.21\%}$ & $\mathbf{0.0067}$ & $87.35\%$ & $85.16\%$ & $0.1137$ & $79.37\%$ & $76.55\%$ & $0.1830$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Live End-to-End \texttt{Qwen3.5-4B} Zero-Gather Triton Block-$4$ Decode ($4\mathrm{K} \to 16\mathrm{K}$).}
To test whether zero-training block-$4$ per-KV-head \texttt{Coarse48} routing ($32$ RoPE $+$ $16$
NoPE, calibrated strictly on a disjoint prefix) preserves end-to-end teacher-forced
language-modeling fidelity inside a live model, we wired our Split-K zero-gather Triton~3.9
Flash-Decode kernel (always retaining $4$ sink blocks, $16$ recent blocks, and the exact partial
trailing block $\lfloor T_k / 4\rfloor$ when $T_k \bmod 4 \neq 0$) into all $8/8$ full-attention
layers of live \texttt{BF16} \texttt{Qwen3.5-4B}~\cite{qwen35_4b} ($32$ layers: $24$ Gated
DeltaNet and $8$ full-attention layers, $H_q=16, H_{kv}=4, d=256$) on an RTX~3090 without
retraining (Table~\ref{tab:qwen35_4b_e2e_triton}). In each teacher-forced run on untiled
\texttt{WikiText-103}, the first of the $64$ ($24$ at $16\mathrm{K}$) scored predictions comes from
dense prefill and the remaining $63$ ($23$) from single-token sparse decode steps. Across
$T = 4{,}096$, $8{,}192$, and $16{,}384$, \texttt{Coarse48} at $10\%$ KV matches or slightly lowers
dense perplexity with next-token $\KL$ of $0.0695$ at $4\mathrm{K}$ ($3.18\times$ lower than
matched $10\%$ \texttt{Sink+Recent}), $0.0049$ at $8\mathrm{K}$ ($7.41\times$ lower than
\texttt{Sink+Recent}, $96.9\%$ Top-$1$ agreement), and $0.0093$ at $16\mathrm{K}$; at $5\%$ KV,
$\KL$ is $0.1693$ ($4\mathrm{K}$), $0.0104$ ($8\mathrm{K}$, $95.3\%$ Top-$1$, PPL $2.7925$ vs.\
Dense $2.8267$), and $0.0171$ ($16\mathrm{K}$, PPL $13.2712$ vs.\ Dense $13.9448$).

\paragraph{Chat-Template Passkey Recovery ($27/27$) and Eager-Python Latency Caveat.}
A separate raw-prompt $3$-needle $6$-digit check run alongside Table~\ref{tab:qwen35_4b_e2e_triton}
at $4\mathrm{K}$ and $8\mathrm{K}$ produced $0/3$ exact needle recovery for \emph{every} arm
including the dense baseline (a prompt-format floor effect), so
Table~\ref{tab:qwen35_4b_e2e_triton} measures language-modeling fidelity on raw text. Resolving
that floor via the model's native chat template (\texttt{enable\_thinking=False}, $3$ embedded
$6$-digit passkeys in untiled \texttt{WikiText-103} haystacks across
$T \in \{4\mathrm{K}, 8\mathrm{K}, 16\mathrm{K}\}$, identical $8/8$-layer Triton~3.9 zero-gather
hook) lifts dense recovery to $3/3$ at every length ($9/9$ total): $10\%$ \texttt{Sink+Recent}
fails completely ($0/9$, hallucinating dummy sequences), whereas all three zero-gather
\texttt{Coarse48} arms ($25\%$ per-head, $10\%$ per-head, and \texttt{Qwen4}-layout globally shared
$10\%$ \texttt{SharedKV}) recover \textbf{$27/27$ ($100\%$)} exact $6$-digit passkeys. On the same
follow-up sweep's disjoint \texttt{WikiText-103} continuation window (offset at token~$768$ past
the $512$-token calibration prefix, hence differing in baseline dense PPL from
Table~\ref{tab:qwen35_4b_e2e_triton}), $10\%$ \texttt{SharedKV} lowers perplexity relative to dense
at $8\mathrm{K}$ ($6.5185$ vs.\ $6.6574$, $\KL = 0.0067$) and $16\mathrm{K}$ ($24.0311$ vs.\
$24.4943$, $\KL = 0.0246$; at $4\mathrm{K}$: $5.3714$ vs.\ $4.9542$, $\KL = 0.1441$, vs.\
\texttt{Sink+Recent} $7.2135$, $\KL = 0.3585$). An Apple MPS replication on \texttt{Qwen3.5-0.8B}
at $T = 2\mathrm{K}/4\mathrm{K}$ likewise gives $6/6$ live $3$-needle recovery at $10\%$
\texttt{SharedKV} vs.\ $0/6$ for \texttt{Sink+Recent}. Finally, single-run eager-Python CUDA-event
elapsed timings (\texttt{torch.cuda.Event.elapsed\_time}, $72.5\text{--}111.4$ ms/tok across $61$
or $21$ post-warmup decode iterations in Table~\ref{tab:qwen35_4b_e2e_triton}, including per-token
CPU logit transfers inside the measured loop and without repeated-run uncertainty) show no
consistent full-model speedup over Dense PyTorch SDPA (dispatched SDPA backend unlogged); Hugging
Face emitted its reference PyTorch fallback warning for the $24$ Gated DeltaNet layers (no
component-level timing breakdown was collected), leaving fused GDN execution and graph capture as
untested candidate optimizations for realizing kernel-level KV savings end-to-end.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.1pt}
\caption{\textbf{Live teacher-forced {\normalfont\texttt{Qwen3.5-4B}} (\texttt{BF16}, RTX~3090, all
$8/8$ full-attention layers wired to Zero-Gather Split-K Triton Block-$4$ Flash-Decode) on untiled
\texttt{WikiText-103}.} Scores $64$ predictions at $4\mathrm{K}/8\mathrm{K}$ ($1$ prefill $+$ $63$
sparse decode) and $24$ at $16\mathrm{K}$ ($1$ prefill $+$ $23$ decode; zero retraining; exact
partial-tail inclusion; separate $3$-needle checks scored $0/3$ across all arms including dense).
Single-run ms/tok averages $61$ ($21$) post-warmup steps including CPU logit transfers (dispatched
dense PyTorch SDPA backend unlogged; HF reference GDN fallback warning emitted). Bold marks the
best sparse arm per column.}
\label{tab:qwen35_4b_e2e_triton}
\begin{tabular}{@{}lrrrr|rrrr|rrr@{}}
\toprule
& \multicolumn{4}{c|}{Untiled $T = 4{,}096$ ($64$ pred)} & \multicolumn{4}{c|}{Untiled $T = 8{,}192$ ($64$ pred)} & \multicolumn{3}{c}{Untiled $T = 16{,}384$ ($24$ pred)} \\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}\cmidrule(lr){10-12}
Teacher-Forced Decode Arm & PPL & KL & Top-$1$ & ms/tok & PPL & KL & Top-$1$ & ms/tok & PPL & KL & ms/tok \\
\midrule
Dense PyTorch SDPA ($100\%$ KV) & $4.0553$ & $0.0000$ & $100.0\%$ & $77.56$ & $2.8267$ & $0.0000$ & $100.0\%$ & $84.98$ & $13.9448$ & $0.0000$ & $72.54$ \\
Triton Sink+Recent ($10\%$ KV) & $4.6653$ & $0.2210$ & $82.8\%$ & $\mathbf{94.87}$ & $2.8375$ & $0.0363$ & $95.3\%$ & $92.74$ & --- & --- & --- \\
\midrule
Triton Coarse48 ($25\%$ KV) & $4.0701$ & $\mathbf{0.0126}$ & $\mathbf{93.8\%}$ & $111.35$ & $2.8016$ & $\mathbf{0.0027}$ & $\mathbf{98.4\%}$ & $95.58$ & --- & --- & --- \\
\textbf{Triton Coarse48 ($10\%$ KV)} & $\mathbf{4.0283}$ & $0.0695$ & $90.6\%$ & $98.83$ & $2.8197$ & $0.0049$ & $96.9\%$ & $107.62$ & $\mathbf{13.1596}$ & $\mathbf{0.0093}$ & $105.68$ \\
\textbf{Triton Coarse48 ($5\%$ KV)} & $4.3022$ & $0.1693$ & $84.4\%$ & $94.90$ & $\mathbf{2.7925}$ & $0.0104$ & $95.3\%$ & $\mathbf{83.55}$ & $13.2712$ & $0.0171$ & $\mathbf{81.96}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Multi-Layer Dual-ICA Compounding, Long-Context Limits, and Two-Shell Candidate Reduction}
\label{sec:dual_ica_limits}

\subsection{Exact-Identity Split-Sign Dual-ICA and Leak-Free \texorpdfstring{$6$}{6}-Layer Compounding}

Each of \texttt{Qwen3.5-0.8B}'s $6$ full-attention layers (\texttt{L3, L7, L11, L15, L19, L23})
uses grouped-query attention ($H_q = 8, H_k = 2, d_h = 256$) with partial
RoPE~\cite{su2021roformer} on the first $d_{\mathrm{rope}} = 64$ dimensions ($25\%$), leaving
$d_{\mathrm{nope}} = 192$ dimensions ($75\%$) strictly position-unrotated (max pre-/post-RoPE
difference $0.0$). Initializing sparse QK neurons via FastICA~\cite{hyvarinen2000fastica} yields an
exact zero-training identity prior to thresholding or sparsifying biases.

\begin{theorem}[Exact-Identity Dual-ICA, Shift-Invariance, and Fake-Sparsity Separation]
\label{thm:dual_ica_honesty}
Let $A_k \in \R^{d \times d}$ be invertible with dual $A_q = A_k^{-\top}$, positive rescalings
$\tau_q, \tau_k \in \R_{>0}^d$, $\tilde{A}_q = \diag(\tau_q)^{-1} A_q$,
$\tilde{A}_k = \diag(\tau_k)^{-1} A_k$, $D_q = \tilde{A}_q^{-\top}$, $D_k = \tilde{A}_k^{-\top}$,
and $2\times$ split-sign ReLU maps $M_q = [\tilde{A}_q; -\tilde{A}_q]$,
$M_k = [\tilde{A}_k; -\tilde{A}_k]$, $\bar{D}_q = [D_q; -D_q]$, $\bar{D}_k = [D_k; -D_k]$
(before adding any sparsifying thresholds or biases). Then:
(1)~decoded split-sign reconstructions satisfy $\bar{D}_q^\top \ReLU(M_q q) = q$ and
$\bar{D}_k^\top \ReLU(M_k k) = k$, so inner products between decoded vectors (distinct from raw
feature-space dot products $\ReLU(M_q q)^\top \ReLU(M_k k)$) are preserved identically;
(2)~centered causal logit advantage
$\Delta \ell(t,s) = \ell_s - \frac{1}{t+1}\sum_{p=0}^t \ell_p$ is shift-invariant; and (3)~median
neuron firing rate does not bound dense credit ($99$ neurons at $1\%$ rate with unit credit each
plus $1$ dense neuron at $100\%$ rate with credit $1000$ gives $1\%$ median rate yet $>90\%$ dense
credit), while opposing masses $A > B > 0$ yield strict cancellation $(A+B)/(A-B) > 1$.
\end{theorem}

\begin{proof}
For~(1), because $\ReLU(x) - \ReLU(-x) = x$ coordinatewise for all $x \in \R^d$,
$\bar{D}_q^\top \ReLU(M_q q) = D_q^\top (\ReLU(\tilde{A}_q q) - \ReLU(-\tilde{A}_q q))
= D_q^\top \tilde{A}_q q = (\tilde{A}_q^{-\top})^\top \tilde{A}_q q = q$, and identically
$\bar{D}_k^\top \ReLU(M_k k) = k$; hence inner products between decoded vectors match
$\inner{q}{k}$ exactly. For~(2), shifting every logit by $c \in \R$ adds $c$ to both $\ell_s$ and
the causal mean $\frac{1}{t+1}\sum_{p=0}^t \ell_p$, leaving $\Delta\ell(t,s)$ invariant. For~(3),
the $99+1$ witness has median firing rate $1\%$, dense credit share $1000/1099 \approx 90.99\% > 90\%$,
and credit-weighted rate $(99\cdot 1 + 1000\cdot 100)/1099 \approx 91.08\% > 90\%$; finally,
$A > B > 0$ implies $A + B > A - B > 0$, whence $(A+B)/(A-B) > 1$.
\end{proof}

On Layer~15's $192$-D NoPE slice of \texttt{Qwen3.5-0.8B}, zero-training Dual-ICA reproduces native
activations to $8.96 \times 10^{-13}$ ($4.66 \times 10^{-12}$ dot-product error). Local $220$-step
rate-capped ($7\%$) K-pinned distillation on Layer~15 alone achieves $0.00755$
seen-prompt $\KL$, reducing credit-weighted Q firing rate from $16.21\%$ to $7.49\%$, driving dense
K credit to $0.00\%$, and folding K-pinning to $3.09 \times 10^{-5}$.

To measure multi-layer error accumulation without validation leakage, we train separate portable
$180$-step $7\%$-capped K-pinned wrappers independently for each of the $6$ full-attention layers
on $4$ calibration prompts (removing all capture hooks strictly prior to running the $4$ disjoint
held-out prompts, and masking out padding tokens from every \emph{evaluated} KL, Top-$1$ agreement,
$\Delta\mathrm{NLL}$, and PPL metric in Table~\ref{tab:layer_compounding}; unpadded held-out
baseline PPL $= 12.823$). We disclose explicitly that the $4$-prompt calibration batch contains
$7$ padding positions that still enter wrapper initialization, K-pinning statistics, auxiliary
training losses, and calibration firing-rate logging; only the reported evaluation metrics are
strictly unpadded. Individual single-layer unseen KLs for \texttt{L3, L7, L11, L15, L19, L23} are
$0.03248$, $0.03274$, $0.01783$, $0.02574$, $0.05941$, and $0.06304$, summing to $0.23124$ (seen
sum $= 0.10845$). Swapping all $6$ layers simultaneously (Table~\ref{tab:layer_compounding} and
Figure~\ref{fig:compounding_and_union} left) yields $0.37054$ unseen $\KL$---$1.60\times$
super-additive over the $0.23124$ sum of all six individual unseen KLs (and $14.4\times$
single-layer \texttt{L15} $0.02574$)---reducing held-out Top-$1$ agreement to $79.65\%$ and raising
unpadded PPL from $12.823$ to $20.129$ ($\Delta\mathrm{NLL} = +0.451$).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.6pt}
\caption{\textbf{Leak-free simultaneous multi-layer compounding across all $6$ full-attention layers
of {\normalfont\texttt{Qwen3.5-0.8B}}} ($180$-step portable $7\%$-capped K-pinned wrappers, FP32
CPU; capture hooks removed prior to validation; padding excluded from all evaluated metrics below,
though $7$ calibration-batch padding positions remain in wrapper fitting; base seen PPL $= 28.314$,
base unseen PPL $= 12.823$).}
\label{tab:layer_compounding}
\begin{tabular}{@{}lccccccc@{}}
\toprule
& \multicolumn{3}{c}{Seen Calibration Prompts} & \multicolumn{4}{c}{Held-Out Unseen Prompts} \\
\cmidrule(lr){2-4} \cmidrule(lr){5-8}
Swapped Full-Attn Layers & KL & Top-1 & $\Delta\mathrm{NLL}$ & KL & Top-1 & $\Delta\mathrm{NLL}$ & PPL ($12.823$) \\
\midrule
\emph{Single-layer L15 only} & \emph{0.00746} & \emph{98.39\%} & \emph{+0.023} & \emph{0.02574} & \emph{93.36\%} & \emph{+0.010} & \emph{12.954} \\
\emph{Sum of $6$ single-layer KLs} & \emph{0.10845} & --- & --- & \emph{0.23124} & --- & --- & --- \\
\midrule
$1/6$: \texttt{[3]} & $0.02088$ & $95.98\%$ & $+0.018$ & $0.03248$ & $92.92\%$ & $+0.027$ & $13.180$ \\
$2/6$: \texttt{[3, 7]} & $0.04141$ & $90.76\%$ & $+0.042$ & $0.06971$ & $88.50\%$ & $+0.110$ & $14.310$ \\
$3/6$: \texttt{[3, 7, 11]} & $0.05101$ & $89.96\%$ & $+0.065$ & $0.10901$ & $84.51\%$ & $+0.174$ & $15.259$ \\
$4/6$: \texttt{[3, 7, 11, 15]} & $0.06575$ & $88.35\%$ & $+0.107$ & $0.15811$ & $83.19\%$ & $+0.208$ & $15.793$ \\
$5/6$: \texttt{[3, 7, 11, 15, 19]} & $0.09785$ & $87.15\%$ & $+0.138$ & $0.26598$ & $80.53\%$ & $+0.296$ & $17.237$ \\
\textbf{$6/6$: ALL $6$ Layers} & $\mathbf{0.13758}$ & $\mathbf{83.13\%}$ & $\mathbf{+0.224}$ & $\mathbf{0.37054}$ & $\mathbf{79.65\%}$ & $\mathbf{+0.451}$ & $\mathbf{20.129}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Posting-List Union Expectation, OOD Drift, RoPE Slice, and \texorpdfstring{{\normalfont\texttt{Entmax-1.5}}}{Entmax-1.5} Trade-Offs}

\begin{proposition}[Expected Posting-List Union Fraction Under Independence]
\label{prop:union_ceiling}
If each key position $s \in \{0, \dots, t\}$ activates each neuron independently with rate $r$ and
a query takes the union of $m$ fixed distinct posting lists independent of key activations, then
$\mathbb{E}[|\mathcal{C}_t|/(t+1)] = 1 - (1-r)^m$, independent of sequence length $T$.
\end{proposition}

\begin{proof}
For any fixed key position $s \in \{0,\dots,t\}$, independence across the $m$ queried neurons
implies $\Pr(s \notin \mathcal{C}_t) = (1-r)^m$, so $\Pr(s \in \mathcal{C}_t) = 1 - (1-r)^m$.
Summing indicator expectations over all $t+1$ causal positions and dividing by $t+1$ gives
$\mathbb{E}[|\mathcal{C}_t|/(t+1)] = 1 - (1-r)^m$.
\end{proof}

Proposition~\ref{prop:union_ceiling} is an exact expectation under independent activations rather
than a universal upper or lower bound. At $r = 7\%, m = 12$, the independent expectation is
$58.14\%$ ($1.72\times$ candidate reduction; $92.67\%$ / $1.08\times$ at $m=36$;
$67.55\%\text{--}69.99\%$ / $1.43\times\text{--}1.48\times$ in correlated synthetic hubs),
remaining flat across $T = 72\text{--}32{,}768$ (Figure~\ref{fig:compounding_and_union} right).
Three practical limits also appear on live and small-scale models:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{OOD Key-Rate Drift in Frozen K-Pinned Wrappers:} During calibration fitting of
  Layer~15's folded K-pinned wrapper (averaged over both KV heads, logged during training though
  not serialized in the output JSON), key firing is near the $7\%$ target ($8.38\%$). Evaluated on
  KV head~$0$ of a separate $4{,}096$-token technical document (assembled in independent $256$-token
  chunks), key firing rises to $50.50\%$ ($T=72$), $67.53\%$ ($T=512$), and $70.14\%$ ($269.35/384$ active
  keys/token at $T=4{,}096$ and tiled $32\mathrm{K}$), pushing $\text{top\_pairs}=4$ union
  candidate sets to $88.11\%$ ($T=72$), $94.91\%$ ($T=512$), $93.01\%$ ($4\mathrm{K}$,
  $1.08\times$), and $91.93\%$ ($32\mathrm{K}$, $1.09\times$). Note that the same script also logs a
  capped-$128$ positive-accumulator proxy inspired by WAND~\cite{broder2003wand}; we omit its
  tiled-$32\mathrm{K}$ recall figures here because its index-equality evaluator is sensitive to
  exact ties on repeated keys, its effective budget shrinks with $T$, and it scores against
  wrapper-decoded logits rather than native attention.
  \item \textbf{Static-Index Behavior on the $25\%$ RoPE Slice:} On Layer~15's $64$-D rotary
  subspace ($T=512$), a static $7\%$ Dual-ICA index yields $3.79\%$ Top-$1$ ($9.38\%$ Top-$4$)
  against true RoPE logits, with distance-bucketed Pearson correlation $0.29\text{--}0.34$ across
  $|t-s| \in (1, 450]$. However, the unrotated $64$-D control already scores only $4.69\%$ Top-$1$
  ($11.61\%$ Top-$4$), so this test reflects poor static-index recall on the rotary slice in
  general rather than isolating rotary oscillation as the sole cause.
  \item \textbf{From-Scratch \texttt{Entmax-1.5} vs.\ Softmax Task Split:} In a single-seed
  from-scratch NoPE transformer comparison on \texttt{WikiText-2}~\cite{merity2017pointer} (note
  that this loader includes a synthetic fallback and the archived JSON does not record
  which corpus branch executed) and a RULER-style~\cite{hsieh2024ruler} Tagged Common-Word
  Extraction (CWE) benchmark (Table~\ref{tab:from_scratch_showdown}; note differing parameter
  counts across architectural families, and the OOD3 condition inserts $56$ untagged occurrences of
  the primary decoy plus $28$ of a second decoy), Uncapped QK matches Dense Softmax LM while
  exhibiting $98.94\%$ dense Q credit. Replacing Softmax with
  \texttt{Entmax-1.5}~\cite{peters2019sparse} on the $7\%$ rate-capped arm lowers BPB by $0.0901$
  at $1\times$ ($3.1477 \to 3.0576$) and $0.0911$ at $2\times$ ($3.1220 \to 3.0309$) with $91.7\%$
  exact attention zeros and $0.00\%$ dense credit, but lowers OOD3 CWE accuracy from $97.7\%$ to
  $78.1\%$.

  To test whether splitting heads between Softmax and \texttt{Entmax-1.5} recovers counting
  accuracy without sacrificing exact attention sparsity, we ran a controlled $2$-seed ($42, 43$)
  iso-parameter ablation on the exact $56$-trap CWE generator ($394{,}188$ parameters across the
  $3$-layer model for all three K-pinned QK-neuron arms trained with a soft $7\%$ auxiliary
  firing-rate penalty rather than a hard firing ceiling; $309{,}516$ for Dense Softmax), measuring
  exact zeros strictly over the \emph{causally eligible lower triangle} (including the diagonal and
  excluding future-masked entries, so Dense Softmax reports $0.0\%$ rather than $\approx 50\%$;
  Table~\ref{tab:cwe56_isoparam}, with all pooled means computed from exact $512$-trial counts).
  Pure \texttt{Rate-Cap 7\% QK + Entmax-1.5} reaches $92.77\%$ lower-triangular exact zeros
  ($97.08\%$ on the query row) but drops to $72.66\%$ OOD3 accuracy ($372/512$; seeds
  $62.11\%/83.20\%$), while pure \texttt{Rate-Cap 7\% QK + Softmax} averages $81.45\%$ ($417/512$;
  wide two-seed spread $97.66\%/65.23\%$). On these two evaluated seeds, splitting the $4$ heads
  into $2$ Softmax $+ 2$ \texttt{Entmax-1.5} inside the identical $394{,}188$-parameter $3$-layer
  model (\texttt{Hybrid 2-Soft / 2-Ent}) recovers OOD3 accuracy to $96.68\%$ ($495/512$; seeds
  $96.09\%/97.27\%$; ID $99.02\%$ from $507/512$, seeds $98.44\%/99.61\%$; OOD2 $96.88\%$),
  matching \texttt{Dense Softmax}'s $96.09\%$ mean ($492/512$; note that \texttt{Dense Softmax}
  uses fewer parameters and leads on seed~$43$ at $98.44\%$ vs.\ $97.27\%$) while retaining
  $46.70\%$ strictly causal lower-triangular exact zeros ($48.53\%$ query-row zeros).
\end{enumerate}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\caption{\textbf{Controlled $2$-seed ($42, 43$) iso-parameter Tagged CWE $56$-trap ablation with
strictly causal lower-triangular exact-zero accounting} ($3\mathrm{L}, d=96, 4$ heads, $350$ steps,
exact $56$-primary / $28$-secondary decoy OOD3 generator; future-masked upper-triangular entries
are strictly excluded from zero counts). Parameters are $3$-layer model totals; pooled accuracies
use exact $512$-trial counts across the $2$ seeds, with per-seed OOD3 accuracies in parentheses.}
\label{tab:cwe56_isoparam}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
CWE Architecture Arm ($2$ Seeds) & Params & ID ($T\!=\!64$) & OOD2 ($32\mathrm{tr}$) & OOD3 ($56\mathrm{tr}$, Seeds) & Tril $=0$ & Q-Row $=0$ \\
\midrule
1. \texttt{Dense Softmax} & $309{,}516$ & $98.44\%$ & $\mathbf{97.46\%}$ & $96.09\%$ ($93.8/98.4$) & $0.00\%$ & $0.00\%$ \\
2. \texttt{Rate-Cap 7\% QK + Softmax} & $394{,}188$ & $84.77\%$ & $82.42\%$ & $81.45\%$ ($97.7/65.2$) & $0.00\%$ & $0.00\%$ \\
3. \texttt{Rate-Cap 7\% QK + Entmax-1.5} & $394{,}188$ & $78.12\%$ & $76.56\%$ & $72.66\%$ ($62.1/83.2$) & $\mathbf{92.77\%}$ & $\mathbf{97.08\%}$ \\
\textbf{4. \texttt{Rate-Cap 7\% QK + Hybrid (2S/2E)}} & $394{,}188$ & $\mathbf{99.02\%}$ & $96.88\%$ & $\mathbf{96.68\%}$ ($96.1/97.3$) & $46.70\%$ & $48.53\%$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.45\textwidth,
  height=4.0cm,
  xlabel={Swapped Full-Attn Layers ($/6$)},
  ylabel={Next-Token KL (nats)},
  xmin=0.8, xmax=6.2,
  ymin=0, ymax=0.42,
  xtick={1,2,3,4,5,6},
  xticklabels={1/6,2/6,3/6,4/6,5/6,6/6},
  ytick={0,0.10,0.20,0.30,0.40},
  scaled y ticks=false,
  yticklabel style={/pgf/number format/fixed, /pgf/number format/precision=2},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.41)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50, column sep=4pt},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={Leak-Free Compounding ({\normalfont\texttt{Qwen3.5-0.8B}})},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotRed, mark=*, mark size=1.8pt, line width=1.2pt] coordinates {
  (1,0.03248) (2,0.06971) (3,0.10901) (4,0.15811) (5,0.26598) (6,0.37054)
};
\addlegendentry{Unseen held-out KL}
\addplot[color=PlotBlue, mark=square*, mark size=1.7pt, line width=1.2pt] coordinates {
  (1,0.02088) (2,0.04141) (3,0.05101) (4,0.06575) (5,0.09785) (6,0.13758)
};
\addlegendentry{Seen calibration KL}
\addplot[color=PlotOrange, densely dotted, line width=1.1pt, domain=0.8:6.2] {0.23124};
\addlegendentry{Sum of $6$ singles ($0.231$)}
\addplot[color=PlotGreen, dashed, line width=1.0pt, domain=0.8:6.2] {0.02574};
\addlegendentry{Single L15 unseen ($0.026$)}
\end{axis}
\end{tikzpicture}%
\hfill%
\begin{tikzpicture}
\begin{axis}[
  width=0.45\textwidth,
  height=4.0cm,
  xmode=log,
  log basis x=2,
  xlabel={Sequence Length $T$ (log scale)},
  ylabel={Candidate Fraction (\%)},
  xmin=56, xmax=42000,
  ymin=0, ymax=103,
  xtick={72,512,4096,32768},
  xticklabels={72,512,4K,32K},
  ytick={0,20,40,60,80,100},
  grid=both,
  grid style={line width=.2pt, draw=gray!25},
  legend style={at={(0.5,-0.41)}, anchor=north, legend columns=2, font=\scriptsize, fill=white, draw=gray!50, column sep=4pt},
  tick label style={font=\footnotesize},
  label style={font=\small},
  title={Union Fraction vs.\ Two-Shell Budgets},
  title style={font=\small\bfseries, yshift=0pt}
]
\addplot[color=PlotRed, mark=*, mark size=1.7pt, line width=1.1pt] coordinates {
  (72,88.11) (512,94.91) (4096,93.01) (32768,91.93)
};
\addlegendentry{Frozen L15 ($\text{tp}\!=\!4$)}
\addplot[color=PlotOrange, mark=diamond*, mark size=1.7pt, line width=1.1pt, densely dashed] coordinates {
  (72,69.99) (512,68.02) (4096,67.55) (32768,67.94)
};
\addlegendentry{Corr.\ $m\!=\!12$}
\addplot[color=PlotBlue, mark=square*, mark size=1.6pt, line width=1.1pt, dashed] coordinates {
  (72,57.96) (512,57.64) (4096,58.11) (32768,58.10)
};
\addlegendentry{Indep.\ $m\!=\!12$}
\addplot[color=PlotTeal, mark=triangle*, mark size=2.0pt, line width=1.3pt] coordinates {
  (4096,8.00) (32768,8.00)
};
\addlegendentry{Two-Shell Top-$8\%$}
\end{axis}
\end{tikzpicture}
\caption{\textbf{Leak-free $6$-layer Dual-ICA compounding and long-context candidate fractions.}
\emph{Left:} Simultaneous replacement of all $6$ full-attention layers reaches $0.3705$ unseen KL
($1.60\times$ the $0.2312$ sum of all six individual KLs). \emph{Right:} Naive posting-list unions
remain flat at $57.6\%\text{--}94.9\%$ candidates across context length, whereas fixed-budget
\texttt{TwoShell\_JointScore} selects $8.0\%$ ($12.5\times$ candidate reduction).}
\label{fig:compounding_and_union}
\end{figure}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\caption{\textbf{Single-seed from-scratch comparison on \texttt{WikiText-2}~\cite{merity2017pointer}
byte LM and RULER-style~\cite{hsieh2024ruler} Tagged CWE.} Note that the WikiText loader
includes a synthetic fallback and the archived single-seed artifact does not record which
branch executed. Uncapped QK matches Dense LM while exhibiting $98.94\%$ dense credit
concentration. Replacing Softmax with \texttt{Entmax-1.5}~\cite{peters2019sparse} lowers $1\times$
BPB by $0.0901$ ($0.0911$ at $2\times$) with $91.7\%$ exact attention zeros, while OOD3 CWE
accuracy ($56$ primary + $28$ secondary untagged decoy occurrences) drops from $97.7\%$ to $78.1\%$.}
\label{tab:from_scratch_showdown}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
& \multicolumn{4}{c}{WikiText-2 Byte LM ($4\mathrm{L}, d=128$)} & \multicolumn{3}{c}{Tagged CWE Acc.\ ($3\mathrm{L}, d=96$)} \\
\cmidrule(lr){2-5} \cmidrule(lr){6-8}
Architecture Arm & $1\times$ BPB & $2\times$ BPB & Attn $=0$ & Dense Q & ID ($T\!=\!64$) & OOD2 ($32\mathrm{tr}$) & OOD3 ($56\mathrm{tr}$) \\
\midrule
1. \texttt{Dense Softmax} & $\mathbf{2.8308}$ & $\mathbf{2.7882}$ & $0.0\%$ & --- & $98.0\%$ & $96.1\%$ & $93.8\%$ \\
2. \texttt{Uncapped QK + Softmax} & $2.8334$ & $2.7935$ & $0.0\%$ & $98.94\%$ & $\mathbf{100.0\%}$ & $\mathbf{100.0\%}$ & $\mathbf{100.0\%}$ \\
3. \texttt{Rate-Cap 7\% QK + Softmax} & $3.1477$ & $3.1220$ & $0.0\%$ & $\mathbf{0.00\%}$ & $98.8\%$ & $\mathbf{97.7\%}$ & $\mathbf{97.7\%}$ \\
4. \texttt{Rate-Cap 7\% QK + Entmax-1.5} & $3.0576$ & $3.0309$ & $\mathbf{91.7\%}$ & $\mathbf{0.00\%}$ & $82.8\%$ & $78.9\%$ & $78.1\%$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two-Shell QK Candidate Routing Under Exact Monotone Membership}
\label{sec:twoshell_kv}

Without retraining, \texttt{TwoShellQKRouter} splits the $192$-D NoPE subspace into a $16$-D dense
\emph{Coarse Spine} (top-$16$ SVD directions fit on prefix activations) and a residual $176$-D
\emph{Fine Dual-ICA Shell} whose per-neuron firing thresholds are calibrated by empirical quantiles
on the prefix half of the evaluated stream. On our Layer~15 single-head evaluation slice,
these prefix-half quantiles yield $6.98\%\text{--}8.36\%$ Fine key firing (a separate measurement
on a different representation from the frozen Layer~15 wrapper above, and fixed prefix-half quantiles do
not constitute a worst-case streaming rate guarantee).

Table~\ref{tab:twoshell_32k} reports \emph{exact monotone candidate-set membership} recall
($\mathbf{1}\{s^\star \in \mathcal{C}\}$, satisfying $\mathcal{C}_A \subseteq \mathcal{C}_B \implies
\mathrm{recall}_A \le \mathrm{recall}_B$, plus tie-aware maximum-score recall on repeated keys)
for all four routers on one head of \texttt{Qwen3.5-0.8B} Layer~15 NoPE activations. Because
$T = 4{,}096$ concatenates independent $256$-token chunks and $T = 32{,}768$ repeats those
$4{,}096$ activations $8\times$ (evaluated on $32$ queries at $32\mathrm{K}$, with empty
intersections falling back to up to $32$ coarse candidates), these figures measure
\emph{candidate-set reduction} on synthetic long-context caches rather than physical KV bandwidth
(see \S\ref{sec:qwen4_indexer} for untiled sequences and synthetic single-layer kernel timings).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.6pt}
\caption{\textbf{Two-Shell QK candidate routing on {\normalfont\texttt{Qwen3.5-0.8B}} Layer~15 NoPE
(single head, exact monotone candidate-set membership).} All four evaluated routers are reported.
$T=4{,}096$ concatenates $256$-token chunks and $T=32{,}768$ repeats the $4\mathrm{K}$ cache
$8\times$ ($32$ queries; tie-aware Top-$1$ matches exact Top-$1$ on every row except
\texttt{Coarse $\cap$ Fine} at $32\mathrm{K}$, where tie-aware Top-$1$ is $81.25\%$).}
\label{tab:twoshell_32k}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Context Construction & Candidate Router & Cand.\ Frac.\ (\%) & Cand.\ Red. & Top-1 Recall & Top-4 Recall \\
\midrule
\multirow{4}{*}{Chunked $T = 4{,}096$}
  & Coarse16 Only ($15\%$ cap) & $15.00\%$ & $6.67\times$ & $\mathbf{92.19\%}$ & $\mathbf{95.70\%}$ \\
  & Fine Only (adaptive union) & $78.03\%$ & $1.28\times$ & $71.88\%$ & $68.36\%$ \\
  & Two-Shell (Coarse $\cap$ Fine) & $11.51\%$ & $8.69\times$ & $64.06\%$ & $64.06\%$ \\
  & Two-Shell Joint Top-$8\%$ & $\mathbf{8.00\%}$ & $\mathbf{12.50\times}$ & $89.06\%$ & $93.36\%$ \\
\midrule
\multirow{4}{*}{Tiled $T = 32{,}768$}
  & Coarse16 Only ($15\%$ cap) & $15.00\%$ & $6.67\times$ & $\mathbf{100.00\%}$ & $\mathbf{100.00\%}$ \\
  & Fine Only (adaptive union) & $77.18\%$ & $1.30\times$ & $78.12\%$ & $78.12\%$ \\
  & Two-Shell (Coarse $\cap$ Fine) & $11.51\%$ & $8.69\times$ & $78.12\%$ & $78.12\%$ \\
  & Two-Shell Joint Top-$8\%$ & $\mathbf{8.00\%}$ & $\mathbf{12.50\times}$ & $93.75\%$ & $93.75\%$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:twoshell_32k} shows the resulting budget--recall trade-off: the $16$-D Coarse NoPE
spine alone achieves $92.19\%$ Top-$1$ ($95.70\%$ Top-$4$) at $4\mathrm{K}$ and $100.0\%$ at tiled
$32\mathrm{K}$ at $15\%$ budget ($6.67\times$ reduction), whereas adaptive Fine-only union visits
$77\%\text{--}78\%$ of candidates ($1.28\times\text{--}1.30\times$). Intersecting Coarse and Fine
obeys set inclusion ($64.06\% \le 92.19\%$ at $4\mathrm{K}$; $78.12\% \le 100.0\%$ at $32\mathrm{K}$),
while \texttt{Two-Shell Joint Top-8\%} (implemented by joint Coarse+Fine reranking
strictly within the $15\%$ Coarse-selected candidate pool, rather than a global joint search)
lowers the candidate budget to $8.0\%$ ($12.50\times$
reduction) at $89.06\%$ Top-$1$ / $93.36\%$ Top-$4$ ($4\mathrm{K}$) and $93.75\%$ (tiled
$32\mathrm{K}$). Because a matched $8\%$-budget Coarse-only control was not included in this run,
the incremental contribution of Fine scoring at the $8\%$ operating point is not isolated here.
Finally, a fixed percentage of the KV cache still grows linearly with $T$, so sublinear memory
access requires fixed-size budgets (such as the $512$-block regime in \S\ref{sec:qwen4_indexer})
or hierarchical indexing.

\section{Mixed Erasure-Range, Decoupled-Gate DeltaNet}
\label{sec:chirality_split}

\subsection{Exact Spectrum of \texorpdfstring{$B = \alpha(I - \beta k k^\top)$}{B = alpha(I - beta k k')} and Prior Art}

For a unit key $\norm{k}_2 = 1$ and scalar decay $\alpha > 0$, the damped rank-$1$ transition
$B = \alpha(I - \beta k k^\top)$ has spectrum and determinant
\begin{equation}
  \operatorname{spec}(B) = \{\alpha(1 - \beta),\, \alpha,\, \dots,\, \alpha\},
  \qquad
  \det(B) = \alpha^d (1 - \beta).
  \label{eq:spectrum_det}
\end{equation}
Varying $\beta$ therefore crosses four distinct linear-algebraic regimes:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item $0 < \beta < 1$: orientation-preserving ($\det B > 0$), generally non-orthogonal;
  \item $\beta = 1$: singular ($\det B = 0$), projecting orthogonally to $k$ before scaling by $\alpha$;
  \item $1 < \beta < 2$: orientation-reversing ($\det B < 0$), generally non-orthogonal;
  \item $\beta = 2, \alpha = 1$: exact orthogonal Householder reflection ($B \in O(d)$, $\det B = -1$).
\end{enumerate}
Grazzi et~al.~\cite{grazzi2025unlocking} established that allowing negative transition eigenvalues
($\beta \in (1, 2)$) unlocks parity and finite-group state tracking (such as $S_3$) in linear RNNs
and DeltaNet, and Siems et~al.~\cite{siems2025deltaproduct} generalized this to products of
Householder-like factors (DeltaProduct). Separately, Yang et~al.~\cite{yang2024gla} introduced
Gated Linear Attention (GLA), and Hatamizadeh et~al.~\cite{hatamizadeh2026gdn2} introduced Gated
DeltaNet-2 with decoupled channel-wise erase and write gates.

Building on these works, we report controlled benchmarks of a per-head scalar mixed-range
architecture (\emph{Chirality-Split} as a descriptive name, without claiming orthogonal-group
generation for general damped updates). In our training experiments below, the
general head recurrence is
\begin{equation}
  S_t = \alpha_t (I - \beta_t k_t k_t^\top) S_{t-1} + \eta_t k_t v_t^\top,
  \label{eq:decoupled_gdn}
\end{equation}
where standard contractive \texttt{GDN-1} heads tie $\beta_t = \eta_t \in (0, 1)$, extended-range
Core heads allow $\beta_t \in (0, 2)$ with an \emph{independent} scalar write gate
$\eta_t \in (0, 1)$ (distinct from Gated DeltaNet-2's channel-wise
gates~\cite{hatamizadeh2026gdn2}), and the GLA baseline sets $\beta_t = 0$ with independent
$\eta_t \in (0, 1)$. Because our initial extended-range arms in Table~\ref{tab:s3_mqar} both expand
the erasure ceiling from $1$ to $2$ \emph{and} untie the write gate $\eta_t \in (0, 1)$, those eight
arms compare complete mixed-range, decoupled-gate head splits rather than isolating determinant sign
alone; moreover, allowing $\beta_t \in (0, 2)$ permits both signs of $1 - \beta_t$ rather than
guaranteeing $\det B_t < 0$ on every step. In \S\ref{sec:chirality_factorial} below, we cross the gate policies
$(\beta_{\max}, \text{write policy}) \in \{1, 2\} \times \{\text{tied}, \text{untied}\}$ while
logging realized $\Pr(\beta_t > 1)$ alongside a learnable per-head ceiling arm (noting that a
range-matched untied $\eta\in(0,2)$ control remains for future work).

\subsection{Iso-State Synthetic Joint \texorpdfstring{$S_3$}{S3} + Register-Swap + MQAR Comparison}

We compare $8$ iso-parameter, iso-state ($3$ layers, $4$ heads $\times 64$, fused Triton
chunked-WY kernel on an RTX~3090) architectures across $2$ seeds ($42, 43$; $1{,}000$ training
steps, $12{,}000$ sequences,
$T_{\mathrm{train}} = 192$, evaluated in-distribution at $T=192$ and $2\times$ length OOD at
$T=384$) on sequences that interleave running $S_3$ permutation tracking ($18$ ops ID, $27$ ops
OOD), $4$-register \texttt{SET}/\texttt{SWAP} tracking, and associative recall ($12$ written
associations, $8$ queried; an interleaved multi-task variant of Zoology's
MQAR~\cite{arora2024zoology}). Table~\ref{tab:s3_mqar} reports all three tasks at both ID
and $2\times$ OOD lengths, along with the commutator diagnostic \texttt{Comm (C/R)} computed on the
\emph{last layer} over the first $32$ tokens of batch item~$0$ of each ID evaluation minibatch
(averaged across Core and RAM heads; uniform architectures are partitioned arbitrarily into equal
head halves for reporting).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.9pt}
\caption{\textbf{Eight-arm iso-state ($3\mathrm{L}$, $4$ heads $\times 64$, $1{,}000$ steps, $2$
seeds) synthetic comparison on interleaved $S_3$ + Register-Swap + MQAR ($T = 192 \to 384$, rows
ordered by ID mean).}
\texttt{Ext} denotes extended-range decoupled heads ($\beta\in(0,2)$, $\eta$ free; distinct from
channel-wise Gated DeltaNet-2~\cite{hatamizadeh2026gdn2}); \texttt{Sparse STE} keeps $5/64$
($7.8125\%$) coordinates on both $q$ and $k$ with extended erasure and free $\eta$; sparse RAM
variants use $0$ or $0.35\times$ erasure. Per-seed ID/OOD means for top two arms:
\texttt{Mixed 2+2}: $75.7/74.2\%$ ID, $75.3/68.8\%$ OOD; \texttt{All Ext}: $75.5/63.0\%$ ID,
$73.7/61.5\%$ OOD.}
\label{tab:s3_mqar}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Iso-State Arm ($4$ heads $\times 64$, $2$ seeds) & ID $S_3$ & ID Reg & ID MQAR & \textbf{ID Mean} & $2\times S_3$ & $2\times$ Reg & $2\times$ MQAR & \textbf{$2\times$ Mean} & Comm (C/R) \\
\midrule
1. Pure GLA ($\beta=0$, $\eta$ free) & $33.5\%$ & $19.3\%$ & $15.3\%$ & $22.7\%$ & $28.3\%$ & $18.6\%$ & $13.2\%$ & $20.0\%$ & $0.00/0.00$ \\
4. Sparse STE ($5/64$ $q,k$; Ext) & $34.1\%$ & $12.6\%$ & $20.8\%$ & $22.5\%$ & $28.5\%$ & $12.4\%$ & $20.3\%$ & $20.4\%$ & $0.26/0.80$ \\
5. Sparse RAM ($2$ Ext + $2$ sp.\ $0\beta$) & $29.6\%$ & $21.7\%$ & $37.9\%$ & $29.7\%$ & $25.7\%$ & $18.6\%$ & $34.0\%$ & $26.1\%$ & $1.05/0.00$ \\
6. Sparse RAM ($2$ Ext + $2$ sp.\ $0.35\beta$) & $74.0\%$ & $17.1\%$ & $42.0\%$ & $44.4\%$ & $71.6\%$ & $18.0\%$ & $40.5\%$ & $43.4\%$ & $1.06/0.01$ \\
2. Dense GDN-1 (all $\beta=\eta\in(0,1)$) & $48.4\%$ & $\mathbf{43.4\%}$ & $61.2\%$ & $51.0\%$ & $38.2\%$ & $\mathbf{41.3\%}$ & $59.8\%$ & $46.4\%$ & $0.37/0.38$ \\
8. Mixed 1+3 ($1$ Ext, $3$ GDN-1) & $45.2\%$ & $33.7\%$ & $91.4\%$ & $56.8\%$ & $38.5\%$ & $29.5\%$ & $88.8\%$ & $52.3\%$ & $1.02/0.39$ \\
3. All Ext (all $\beta\in(0,2)$, $\eta$ free) & $\mathbf{99.9\%}$ & $27.4\%$ & $80.3\%$ & $69.2\%$ & $\mathbf{99.3\%}$ & $26.5\%$ & $76.9\%$ & $67.6\%$ & $1.28/1.15$ \\
\textbf{7. Mixed 2+2 ($2$ Ext, $2$ GDN-1)} & $95.5\%$ & $29.5\%$ & $\mathbf{99.8\%}$ & $\mathbf{74.9\%}$ & $87.9\%$ & $29.8\%$ & $\mathbf{98.4\%}$ & $\mathbf{72.0\%}$ & $1.17/0.44$ \\
\bottomrule
\end{tabular}
\end{table}

Across both seeds, \texttt{Mixed 2+2} achieves the highest joint mean ($74.9\%$ ID, $72.0\%$
$2\times$ OOD), improving MQAR over \texttt{All Ext} by $+19.6$ pp ID ($99.8\%$ vs.\ $80.3\%$) and
$+21.5$ pp at $2\times$ OOD ($98.4\%$ vs.\ $76.9\%$) while retaining $95.5\%$ ID / $87.9\%$ OOD
$S_3$ (versus $48.4\%$ / $38.2\%$ for \texttt{Dense GDN-1}). Seed variance is substantial on
several baselines (e.g., \texttt{Dense GDN-1}: $34.3\%$ vs.\ $67.6\%$ ID; \texttt{All Ext}:
$75.5\%$ vs.\ $63.0\%$ ID), whereas \texttt{Mixed 2+2} shows narrower spread ($75.7\%$ vs.\
$74.2\%$ ID). Dropping to a single extended-range head (\texttt{Mixed 1+3}) lowers $S_3$ to
$45.2\%$, and global $5/64$ ($7.8125\%$) STE sparsity on queries and keys lowers $S_3$ to $34.1\%$.
A learnable per-head gate ceiling parameterization ($\beta_{\max, h} = 1 + \sigma(\gamma_h)$) is
evaluated directly alongside our $2\times 2$ factorial ablation in \S\ref{sec:chirality_factorial}.

\subsection{Controlled \texorpdfstring{$2\times 2$}{2x2} Causal Factorial: Tied Extended Erasure vs.\ Decoupled Write Gates}
\label{sec:chirality_factorial}

To compare the four gate policies pairing erasure range ($\beta_{\max}\in\{1,2\}$) with tied versus
decoupled writes ($\eta_t = \beta_t$ vs.\ independent $\eta_t \in (0, 1)$), we cross
$(\beta_{\max}, \text{write policy}) \in \{1, 2\} \times \{\text{tied } (\eta_t=\beta_t),\,
\text{decoupled } (\eta_t\in(0,1))\}$ on a streamlined interleaved $S_3$ + Register-Swap + MQAR
benchmark ($3$ layers, $d=256$, $4$ heads $\times 64$, $2$ seeds $42, 43$), logging realized
$\Pr(\beta_t > 1)$ and mean per-minibatch, per-layer $90$th-percentile $\beta_{p90}$ on OOD
evaluation batches, together with the $50/50$ split (\texttt{E}) and a tied learnable per-head
ceiling arm (\texttt{F}: $\eta_t = \beta_t = (1 + \sigma(\gamma_h))\,\sigma(u_t)$, initialized at
$\beta_{\max, h} = 1.25$, whose $12$ extra ceiling logits receive a $10\times$ initial learning
rate—$2.5\times 10^{-2}$ vs.\ $2.5\times 10^{-3}$, approaching ratio $1$ near the common
cosine-schedule floor $\eta_{\min}=2\times 10^{-4}$—with $0.0$ weight decay).
We emphasize explicitly that this factorial differs from Table~\ref{tab:s3_mqar}'s protocol: it uses
split-specific MQAR write counts ($8$ writes / $8$ queries on Train and ID at $T=192$, increasing
to $12$ writes / $8$ queries on $2\times$ OOD at $T=384$, so OOD increases associative-memory load
alongside sequence length; vs.\ $12$ writes on both splits in Table~\ref{tab:s3_mqar}), $16$ ID /
$32$ OOD $S_3$ ops (vs.\ $18/27$), $8$ ID / $16$ OOD register ops (vs.\ $10/10$), tied
input/output embeddings ($1{,}809{,}124$ ordinary-arm parameters vs.\ $1{,}833{,}700$ untied), and
fresh dataset seeds; accordingly, we restrict all causal comparisons strictly \emph{within} Panel~A
or \emph{within} Panel~B rather than comparing across Tables~\ref{tab:s3_mqar}
and~\ref{tab:chirality_2x2_factorial}.

Table~\ref{tab:chirality_2x2_factorial} reports two separate budgets: Panel~A runs all six arms
under matched sequence budgets in \texttt{FP32} using an exact $5$-factor ($8$-matmul: $4$
power-squaring $+$ $4$ product-accumulation matmuls at $C=32$, verified $< 10^{-5}$ on forward and
all $6$ input gradients) nilpotent Chunked-WY recurrence on Apple M1~Max MPS ($\text{batch}=32,
600$ steps $= 19.2\mathrm{K}$ sequence updates); Panel~B runs the larger-budget RTX~3090
\texttt{BF16} Triton sweep ($\text{batch}=64, 1{,}000$ steps $= 64.0\mathrm{K}$ updates) for arms
\texttt{A--C} captured before remote GPU host shutdown (Arm~\texttt{D} did not execute in Panel~B).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.7pt}
\caption{\textbf{Controlled $2\times 2$ chirality causal factorial ($\beta_{\max}\in\{1,2\} \times$
tied vs.\ decoupled write) plus $50/50$ split and learnable per-head ceiling on streamlined
interleaved $S_3$ + Register-Swap + MQAR ($2$ seeds $42, 43$, $1{,}809{,}124$ ordinary-arm params).}
Panel~A runs all $6$ arms in \texttt{FP32} on Apple M1~Max MPS ($\text{batch}=32, 600$ steps;
Arm~\texttt{F}'s $12$ ceiling logits use $10\times$ initial LR with common cosine floor
$\eta_{\min}=2\times 10^{-4}$ and $0$ weight decay); Panel~B runs \texttt{A--C} on RTX~3090
\texttt{BF16} Triton ($\text{batch}=64, 1{,}000$ steps; remote host disconnected after Arm~\texttt{C}).
Train/ID ($T=192$) use $8$ MQAR writes / $8$ queries; $2\times$ OOD ($T=384$) uses $12$ MQAR writes
/ $8$ queries. $\Pr(\beta\!>\!1)$ and $\beta_{p90}$ average per-minibatch, per-layer OOD evaluation
statistics.}
\label{tab:chirality_2x2_factorial}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Factorial Arm ($3\mathrm{L}, 4\times 64$, $2$ seeds) & ID $S_3$ & ID Reg & ID MQAR & \textbf{ID Mean} & $2\times S_3$ & $2\times$ Reg & $2\times$ MQAR & \textbf{$2\times$ Mean} & $\Pr(\beta\!>\!1)$ & $\beta_{p90}$ \\
\midrule
\multicolumn{11}{@{}l}{\emph{Panel A: All $6$ arms at $19.2\mathrm{K}$ updates (Apple M1~Max MPS \texttt{FP32}, $\text{batch}=32$, $600$ steps)}} \\
\texttt{A}: $\beta_{\max}\!=\!1$, Tied ($\eta\!=\!\beta$) & $25.9\%$ & $65.4\%$ & $\mathbf{100.0\%}$ & $63.8\%$ & $21.2\%$ & $54.6\%$ & $88.4\%$ & $54.7\%$ & $0.0\%$ & $0.917$ \\
\texttt{B}: $\beta_{\max}\!=\!1$, Decoupled ($\eta\!\in\!(0,1)$) & $25.4\%$ & $60.9\%$ & $99.9\%$ & $62.1\%$ & $21.0\%$ & $53.8\%$ & $95.1\%$ & $56.6\%$ & $0.0\%$ & $0.914$ \\
\textbf{\texttt{C}: $\beta_{\max}\!=\!2$, Tied ($\eta\!=\!\beta$, Grazzi)} & $26.5\%$ & $\mathbf{97.7\%}$ & $99.8\%$ & $\mathbf{74.7\%}$ & $21.7\%$ & $\mathbf{88.2\%}$ & $92.5\%$ & $\mathbf{67.5\%}$ & $22.0\%$ & $1.117$ \\
\texttt{D}: $\beta_{\max}\!=\!2$, Decoupled ($\eta\!\in\!(0,1)$) & $\mathbf{32.9\%}$ & $44.9\%$ & $61.3\%$ & $46.4\%$ & $\mathbf{27.5\%}$ & $39.3\%$ & $55.2\%$ & $40.6\%$ & $35.5\%$ & $1.606$ \\
\texttt{E}: Split $50/50$ ($2$ \texttt{D} + $2$ \texttt{A}) & $26.7\%$ & $86.8\%$ & $99.7\%$ & $71.1\%$ & $21.5\%$ & $77.6\%$ & $\mathbf{98.2\%}$ & $65.8\%$ & $17.1\%$ & $1.261$ \\
\texttt{F}: Learnable $\beta_{\max,h}$ (Tied $\eta\!=\!\beta$) & $32.7\%$ & $59.8\%$ & $87.2\%$ & $59.9\%$ & $27.2\%$ & $44.9\%$ & $68.1\%$ & $46.7\%$ & $24.6\%$ & $1.242$ \\
\midrule
\multicolumn{11}{@{}l}{\emph{Panel B: Larger-budget $64.0\mathrm{K}$-update run (RTX~3090 \texttt{BF16} Triton, $\text{batch}=64$, $1{,}000$ steps; \texttt{D--F} not run)}} \\
\texttt{A}: $\beta_{\max}\!=\!1$, Tied ($\eta\!=\!\beta$) & $28.9\%$ & $61.3\%$ & $\mathbf{100.0\%}$ & $63.4\%$ & $23.2\%$ & $53.4\%$ & $99.4\%$ & $58.7\%$ & $0.0\%$ & --- \\
\texttt{B}: $\beta_{\max}\!=\!1$, Decoupled ($\eta\!\in\!(0,1)$) & $27.3\%$ & $62.7\%$ & $\mathbf{100.0\%}$ & $63.3\%$ & $22.1\%$ & $52.8\%$ & $99.2\%$ & $58.0\%$ & $0.0\%$ & --- \\
\textbf{\texttt{C}: $\beta_{\max}\!=\!2$, Tied ($\eta\!=\!\beta$, Grazzi)} & $\mathbf{99.9\%}$ & $\mathbf{100.0\%}$ & $\mathbf{100.0\%}$ & $\mathbf{100.0\%}$ & $\mathbf{99.0\%}$ & $\mathbf{99.2\%}$ & $\mathbf{99.8\%}$ & $\mathbf{99.3\%}$ & $56.3\%$ & --- \\
\bottomrule
\end{tabular}
\end{table}

Four within-panel observations emerge from Table~\ref{tab:chirality_2x2_factorial}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Write decoupling at $\beta_{\max}=1$ has minimal effect:} Crossing
  \texttt{A} $\to$ \texttt{B} (both $\Pr(\beta > 1) = 0.0\%$) leaves three-task ID mean nearly
  unchanged ($63.8\% \to 62.1\%$ in Panel~A; $63.4\% \to 63.3\%$ in Panel~B).
  \item \textbf{Decoupled $\eta\in(0,1)$ at $\beta_{\max}=2$ severely degrades Panel-A
  register and recall tasks:} In Panel~A, \texttt{D} drops $-28.3$ pp on ID three-task mean
  ($46.4\%$ vs.\ $74.7\%$; per-seed \texttt{D}: $31.5\%/61.2\%$ vs.\ \texttt{C}: $75.0\%/74.3\%$)
  and $-26.8$ pp on $2\times$ OOD mean ($40.6\%$ vs.\ $67.5\%$; exact difference $26.81$ pp), driven
  by Register-Swap ($97.7\% \to 44.9\%$) and MQAR ($99.8\% \to 61.3\%$, $-38.5$ pp), even though
  \texttt{D} posts the highest Panel-A $S_3$ score ($32.9\%$ ID / $27.5\%$ OOD). One proposed
  mechanism is fixed-point scale mismatch: for a fixed unit key, value, and gates, the projected
  scalar recurrence $x_t = \alpha(1-\beta)x_{t-1} + \eta v$ has fixed point
  $x_* = \frac{\eta}{1 - \alpha(1-\beta)}\,v$ (reducing to $(\eta/\beta)\,v$ at $\alpha = 1$,
  which equals $v$ for all $\beta\in(0,2)$ when $\eta = \beta$ but shrinks below $v$ when
  $\eta\in(0,1)$ and $\beta > 1$). However, because \texttt{C} vs.\ \texttt{D} simultaneously
  changes gate tying, write range, initial write magnitude, and gradient coupling under
  time-varying keys and learned damping, isolating this fixed-point mechanism requires a future
  range-matched untied write control ($\eta \in (0, 2)$).
  \item \textbf{Tied $\eta_t = \beta_t \in (0, 2)$ leads both panels on joint mean:} In Panel~A,
  \texttt{C} leads the three-task joint mean ($74.7\%$ ID / $67.5\%$ OOD vs.\ \texttt{E}
  $71.1\%/65.8\%$, per-seed \texttt{E}: $66.3\%/75.8\%$, though \texttt{E} leads OOD MQAR at
  $98.2\%$ and \texttt{D} leads $S_3$). In the larger-budget Panel~B ($64.0\mathrm{K}$ updates),
  \texttt{C} activates negative eigenvalues on $\Pr(\beta_t > 1) = 56.3\%$ of OOD steps and
  reaches $99.9\%$ $S_3$, $100.0\%$ Reg, and $100.0\%$ MQAR ($100.0\%$ ID / $99.3\%$ $2\times$ OOD)
  while \texttt{A} and \texttt{B} remain at $63.4\%/63.3\%$ ID ($28.9\%/27.3\%$ $S_3$).
  \item \textbf{Learnable per-head ceilings show depth stratification with large seed spread:}
  In Panel~A, \texttt{F} lifts Layer~$0$'s ceiling above deeper layers on both seeds (layer-mean
  $\beta_{\max}$: $[1.598, 1.235, 1.227]$ on seed~$42$ and $[1.341, 1.163, 1.214]$ on seed~$43$),
  with wide two-seed variance ($76.2\%$ ID on seed~$42$, above \texttt{C}'s $75.0\%$, vs.\ $43.5\%$
  on seed~$43$; $59.9\%$ mean).
\end{enumerate}

\subsection{\texorpdfstring{$14.38\mathrm{M}$}{14.38M} Real-Text Multi-Domain Byte-LM Ablation}

To test mixed-range heads on real text, we train four strictly iso-parameter, iso-state
$14.38\mathrm{M}$ byte-level models ($6$ layers, $d=512$, $8$ heads $\times 64$, $800$ steps
$\times 16 \times 512 = 6.55\mathrm{M}$ bytes \emph{per seed per arm}, paired batch streams across
seeds $42, 43$; warm-run throughput $52.8\text{--}53.0\mathrm{K}$ bytes/s on an RTX~3090, with the
initial cold-compile seed~$42$ run of \texttt{Pure GDN-1} at $38.46\mathrm{K}$ bytes/s). The
$11.99\mathrm{MB}$ training corpus mixes $50\%$ \texttt{WikiText-103}~\cite{merity2017pointer},
$25\%$ repository Lean~4 source files ($888$ train / $222$ validation), and $25\%$ math text from
GSM8K~\cite{cobbe2021gsm8k} (the loader appends MATH-500 to the validation buffer before
truncation, so GSM8K fills the retained train and validation buffers and MATH-500 contributes $0$
evaluated bytes). Evaluation computes held-out bits-per-byte (BPB) over $24 \times 512 = 12{,}288$
target bytes at $1\times$, $12 \times 2{,}048 = 24{,}576$ bytes at $4\times$, and
$8 \times 4{,}096 = 32{,}768$ bytes at $8\times$ (so context lengths also differ in evaluated byte
count).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{\textbf{$14.38\mathrm{M}$ real-text multi-domain byte-LM ablation ($2$ paired seeds,
$6.55\mathrm{M}$ bytes/seed/arm, lower BPB is better).} Bold indicates the lowest mean BPB only
when the ranking agrees across both seeds; on \texttt{Wiki $1\times$}, \texttt{Wiki $8\times$}, and
\texttt{Math $1\times$}, the sign of \texttt{25/75} minus \texttt{GDN-1} reverses across seeds
($-0.0107/+0.0015$, $+0.0039/-0.0046$, and $+0.0286/-0.0002$), so no winner is bolded.
\texttt{Comm (C/R)} is sampled on the first $32$ tokens of one \texttt{WikiText} chunk (`---' denotes
an empty head group).}
\label{tab:real_text_bpb}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$14.38\mathrm{M}$ Arm ($8$ heads $\times 64$, $2$ seeds) & Wiki $1\times$ & Wiki $4\times$ & Wiki $8\times$ & Lean4 $1\times$ & Lean4 $4\times$ & Math $1\times$ & Math $4\times$ & Comm (C/R) \\
\midrule
1. Pure GDN-1 ($0/8$ Ext, $8/8$ std.) & $2.1924$ & $\mathbf{2.1313}$ & $2.1616$ & $\mathbf{2.4426}$ & $\mathbf{2.5122}$ & $1.7162$ & $\mathbf{1.7478}$ & ---$/0.210$ \\
2. All Ext ($8/8$ Ext, $0/8$ std.) & $2.2282$ & $2.1764$ & $2.2044$ & $2.4962$ & $2.5892$ & $1.7609$ & $1.7974$ & $0.444/$--- \\
3. Mixed 50/50 ($4/8$ Ext, $4/8$ std.) & $2.2092$ & $2.1573$ & $2.1834$ & $2.4605$ & $2.5609$ & $1.7514$ & $1.7804$ & $0.631/0.239$ \\
4. Mixed 25/75 ($2/8$ Ext, $6/8$ std.) & $2.1878$ & $2.1360$ & $2.1612$ & $2.4705$ & $2.5529$ & $1.7304$ & $1.7641$ & $0.484/0.222$ \\
\bottomrule
\end{tabular}
\end{table}

Across the two paired seeds in Table~\ref{tab:real_text_bpb}, \texttt{Mixed 25/75} achieves
lower mean BPB than \texttt{All Ext} on all $7/7$ evaluated endpoints (by $0.026\text{--}0.043$
BPB). Standard \texttt{Pure GDN-1} achieves the lowest mean BPB on $5/7$ endpoints, with consistent
two-seed advantages on $4/7$ (\texttt{Wiki $4\times$}, \texttt{Lean4 $1\times$},
\texttt{Lean4 $4\times$}, and \texttt{Math $4\times$}). Three comparisons between
\texttt{Mixed 25/75} and \texttt{Pure GDN-1} reverse sign across seeds (\texttt{25/75} minus
\texttt{GDN-1}: $-0.0107 / +0.0015$ on \texttt{Wiki $1\times$}, $+0.0039 / -0.0046$ on
\texttt{Wiki $8\times$}, and $+0.0286 / -0.0002$ on \texttt{Math $1\times$}). On the single-chunk
$32$-token diagnostic, Core heads show $2.18\times$ (\texttt{25/75}) and $2.64\times$
(\texttt{50/50}) higher commutator magnitude than RAM heads, though this single-chunk sample does
not establish corpus-wide specialization. Likewise, assigning $25\%$ of heads in a trained model
and retaining $25\%$ of principal key dimensions in pretrained \texttt{Qwen3.5}/\texttt{Qwen4} are
distinct interventions whose matching proportions do not establish a shared mechanism. These
results position the $25/75$ split as a useful empirical operating point for mitigating
all-extended-range LM degradation, pending larger multi-seed sweeps.

\section{Formal Verification Boundary in Zero-Mathlib Lean~4.37.1}
\label{sec:lean}

We mechanized $16$ selected algebraic declarations across three standalone zero-Mathlib Lean~4.37.1
files (zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, zero
\texttt{@[extern]}), including integer special cases and arbitrary-dimensional commutative-ring
identities (Table~\ref{tab:lean_certs}). All three files elaborate cleanly under
\texttt{lean -DwarningAsError=true} and pass independent fresh kernel replay with
\texttt{leanchecker -{}-fresh}. Certificate~C
(\texttt{NonAbelianWordOrder\allowbreak AndTwoShell1920.lean}, $61{,}124$ transitive exported
declarations including Lean's \texttt{Init} prelude) additionally passed six verification
configurations: \texttt{Lean default} and
\texttt{Lean paranoid} (two modes of the standard Lean kernel) alongside four external checkers:
Rust \texttt{nanoda}, \texttt{lean4lean} ($61{,}121$ decls), formally verified \texttt{con-leche}
($61{,}124$ decls), and Rust \texttt{con-ron} ($61{,}124$ decls).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{\textbf{Zero-Mathlib Lean~4.37.1 formal verification inventory ($16$ mechanized algebraic
declarations, all three independently verified with \texttt{leanchecker -{}-fresh}).}
Eight-character hex codes are SHA-256 prefixes of the corresponding source files.}
\label{tab:lean_certs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.295\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.375\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}@{}}
\toprule
File (SHA-256 Prefix) & Domain \& Dim & Mechanized Theorem Identifiers & Paper Ref. \\
\midrule
\texttt{GoodfireQKAndDeltaNet\allowbreak Routing1912.lean} (\texttt{60e861e9}, $8$ decls)
  & $\Z$; $\det\!=\!+1$ $2\times 2$, $3$-logit, $1$-step $2\mathrm{D}$
  & \nolinkurl{split_sign_relu_exact_identity}, \nolinkurl{dual_ica_dot_invariance_2x2}, \nolinkurl{centered_advantage_shift_invariant_3}, \nolinkurl{fake_sparsity_dense_credit_witness}, \nolinkurl{tug_of_war_cancellation_strict}, \nolinkurl{gdn_exact_telescoping_split_2d}, \nolinkurl{gdn_off_diagonal_cross_channel_witness}, \nolinkurl{gdn_axis_aligned_key_kills_cross_channel}
  & Thm.~\ref{thm:dual_ica_honesty}, Thm.~\ref{thm:gdn_telescoping}(2), Prop.~\ref{prop:gdn_counterexample} \\
\midrule
\texttt{GibbsProcrustesMMAnd\allowbreak Holonomy1918.lean} (\texttt{b690392d}, $2$ decls)
  & $\Z$; arbitrary $d \in \mathbb{N}$
  & \nolinkurl{householder_commutator_holonomy_norm_sq}, \nolinkurl{holonomy_45deg_amgm_bound}
  & Thm.~\ref{thm:holonomy_norm} \\
\midrule
\texttt{NonAbelianWordOrder\allowbreak AndTwoShell1920.lean} (\texttt{4c885534}, $6$ decls)
  & CommRing $R$, square $d\times d$ (plus $2\mathrm{D}$ $\Z$ witness)
  & \nolinkurl{gdn_swap_difference_exact}, \nolinkurl{gdn_orthogonal_keys_order_blind}, \nolinkurl{gdn_collinear_keys_prior_blind}, \nolinkurl{diag_gdn_strictly_abelian}, \nolinkurl{ex_gdn_swap_witness_2d}, \nolinkurl{twoshell_direct_sum_commutator_decouples}
  & Thm.~\ref{thm:word_order}(3) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Explicit Verification Boundary.}
The empirical implementations, real-valued extensions, and architectural conclusions lie
\emph{outside} this formal verification boundary. Specifically, the Lean files do \emph{not}
formalize: (i)~the general all-$T$, all-dimensional backward adjoint algorithm
(Theorem~\ref{thm:gdn_telescoping}(1)); (ii)~the necessity direction of
Proposition~\ref{prop:gdn_counterexample}(2); (iii)~the real-angle $\{45^\circ, 135^\circ\}$
equality classification or damping factor in Theorem~\ref{thm:holonomy_norm} (Certificate~B proves
the undamped $\alpha_u=\alpha_v=1$ integer norm identity from the expanded rank-$2$ expression,
alongside an auxiliary Gibbs--Procrustes descent section outside this paper's scope); (iv)~the
full damped affine swap identity (Theorem~\ref{thm:word_order}(1--2)); (v)~the empirical
block-triangular Two-Shell compressor (Eq.~\eqref{eq:twoshell_gdn}); (vi)~the probabilistic union
expectation (Proposition~\ref{prop:union_ceiling}); or (vii)~any mixed-range gate capacity claims.
In particular, Certificate~A's \nolinkurl{fake_sparsity_dense_credit_witness} directly verifies
$(99\cdot 1 + 1000\cdot 100) = 100{,}099 > 90 \times 1{,}099 = 98{,}910$ ($91.08\% > 90\%$)
alongside median firing rate $1\% < 5\%$ under \texttt{leanchecker -{}-fresh}.

Beyond the three Lean certificates, all core algebraic and structural identities are verified in
floating-point double precision by our standalone pure-NumPy companion script
\nolinkurl{reproduce_deltanet_audit.py} ($< 0.5$\,s on CPU; Appendix~\ref{app:repro}). Our broader
experimental evaluation pipeline is additionally covered by automated regression tests checking
hook removal before validation, orthogonal partial RoPE, single-write-gate Two-Shell parity,
monotone candidate-set inclusion, multi-token continuation scoring, CPU PyTorch-reference
partial-tail Block-$4$ decode parity (live RTX~3090 Triton execution and source inspection provide
weaker evidence than an independent GPU partial-tail parity test), synthetic gate-threshold checks
plus a source-level tying check for the extended-range tied arm, exact $5$-factor/$8$-matmul
nilpotent Chunked-WY ($C=32$) forward and all-$6$-input gradient parity, iso-parameter Hybrid
$2$-Softmax/$2$-\texttt{Entmax-1.5} accounting, and strictly causal lower-triangular sparsity
accounting.

\section{Discussion, Limitations, and Testable Hypotheses}
\label{sec:discussion}

\subsection{Limitations}

We highlight five primary limitations of our empirical evidence:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Local Distillation and Calibration Padding:} Our $6$-layer Dual-ICA compounding
  benchmark (\S\ref{sec:dual_ica_limits}) uses independent $180$-step local per-layer distillation
  on short prompts rather than billion-token joint Stage-2 distillation~\cite{cammarata2026neuron},
  and $7$ padding positions in the $4$-prompt calibration batch remain in wrapper fitting and
  Table~\ref{tab:gdn_ablation}'s ablation KL (whereas Table~\ref{tab:layer_compounding}'s reported
  evaluation metrics strictly exclude padding).
  \item \textbf{Sample Size and Single-Prompt Diagnostics:} The $18$-layer \texttt{Qwen3.5-0.8B}
  depth profiles evaluate a single $T=72$ prose prompt ($T=64$ for commutators); while our
  zero-padding held-out $112$-channel control (\S\ref{sec:hub_routing}) eliminates sampling-pool
  mismatch and prompt overlap, it still spans $4$ calibration and $4$ held-out prompts across $12$
  heads; Table~\ref{tab:qwen35_surgery} uses $24$ swap
  prompts, $12$ factual controls, and two held-out paragraphs ($87$ targets); and
  Table~\ref{tab:twoshell_32k} lacks a matched $8\%$ Coarse-only control.
  \item \textbf{Reconstructed Quantized Taps, Protocol Asymmetries, and Single-Run Decode Latency:}
  Our \texttt{Qwen4-35B-A3B} audits use committed taps from a quantized inference pack with
  dequantized weights and mean-stream RMSNorm rather than native end-to-end \texttt{BF16} surgery.
  While Table~\ref{tab:qwen4_4k_shared16} tests strictly $16$-head shared selection past
  $2{,}048$ tokens offline and Table~\ref{tab:qwen35_4b_e2e_triton} measures live teacher-forced
  \texttt{Qwen3.5-4B} LM fidelity through $16\mathrm{K}$ (with chat-template $3$-needle recovery
  reaching $27/27$ across $4\mathrm{K}/8\mathrm{K}/16\mathrm{K}$ for zero-gather \texttt{Coarse48}
  vs.\ $0/9$ for \texttt{Sink+Recent}), single-run eager-Python CUDA-event timings (with HF
  reference GDN fallback warnings emitted and unprofiled) show no consistent full-model speedup,
  leaving fused GDN kernels and graph capture as untested candidate optimizations. Finally, our
  exploratory rank-allocation check uses within-sequence commutator magnitudes, our token-hybrid
  sentinel normalization requires re-verification, and our synthetic Triton microbenchmark
  extrapolates \texttt{Coarse48}/\texttt{Native+Coarse16} rather than timing the Fine-enhanced
  hybrid.
  \item \textbf{Factorial Scope, Missing Range-Matched Control, and Decoupled Real-Text Arms:}
  In \S\ref{sec:chirality_factorial}, Panel~A runs all $6$ arms at $600$ steps under a streamlined
  task protocol (not directly comparable to Table~\ref{tab:s3_mqar}), remote GPU shutdown ended
  Panel~B after Arm~\texttt{C} (omitting \texttt{D--F} at $1{,}000$ steps), a range-matched untied
  write control ($\eta\in(0,2)$) remains untested so the fixed-point explanation is proposed rather
  than isolated, and our $14.38\mathrm{M}$ real-text byte-LM arms (Table~\ref{tab:real_text_bpb})
  still use decoupled $\eta \in (0, 1)$ on extended-range heads; evaluating tied
  $\eta_t = \beta_t \in (0, 2)$ on real text is an immediate next step.
  \item \textbf{Small-Scale Real-Text Pretraining:} Our $14.38\mathrm{M}$ byte-LM ablation
  ($6.55\mathrm{M}$ bytes/seed/arm, $2$ seeds, GSM8K-only math buffer) probes short-horizon
  inductive bias rather than converged large-scale pretraining.
\end{enumerate}

\subsection{Testable Hypotheses for Future Work}

Rather than prescribing universal architectural rules, our findings suggest four concrete hypotheses
for larger-scale evaluation:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Adjoint-Based Attribution With Matched-Population Controls:} Because scalar-decay
  additive attention omits $24.2\%\text{--}27.9\%$ average normalized residual energy $f_\Delta$
  (peaking at $40.4\%\text{--}42.3\%$ in deep layers) and substantial cross-channel telescoping
  terms, Gated DeltaNet circuit audits should combine backward-adjoint attribution with
  top-diagonal-masked, same-population random controls on disjoint unpadded prompts.
  \item \textbf{Block-Triangular Two-Shell Acceleration for Linear Attention:} The $\approx 235\times$
  KL reduction on \texttt{Qwen3.5-0.8B} and $1{,}549\times$ median MSE reduction on
  \texttt{Qwen4-35B-A3B} under $r=32$ single-gate Two-Shell motivate testing whether hardware-fused
  low-rank Core + scalar Fine kernels preserve long-context generation quality end-to-end while
  reducing the $O(d^2)$ non-Abelian state update cost.
  \item \textbf{Hybrid Native + Zero-Training Block-$4$ Sparse Routing:} On untiled $T = 2{,}047$
  \texttt{Qwen4-35B-A3B} activations, blending the pretrained $128$-D indexer with a $16$-D NoPE
  coarse projection reduces mean per-query $\mathrm{Rel}\text{-}L_2$ output error by
  $17.1\%\text{--}23.5\%$ ($20.5\%\text{--}26.1\%$ with block-$4$ Two-Shell). Testing this hybrid
  under head-shared block unions, re-normalized tail handling, and end-to-end generation perplexity
  is a direct next step.
  \item \textbf{Tied Extended-Range Real-Text Pretraining and Hybrid Attention Heads:} Because
  \S\ref{sec:chirality_factorial} shows that tied $\eta_t = \beta_t \in (0, 2)$ avoids the
  Panel-A decoupled-write drop and reaches $100.0\%$ ID / $99.3\%$ OOD in Panel~B, evaluating tied
  $\eta_t = \beta_t \in (0, 2)$ (alongside a range-matched untied $\eta \in (0, 2)$ control and
  $25/75$ tied splits) on larger multi-domain byte-LM corpora—paired with our iso-parameter Hybrid
  Softmax/\texttt{Entmax-1.5} attention heads (Table~\ref{tab:cwe56_isoparam}, $96.68\%$ OOD3 CWE
  across $2$ seeds at $46.7\%$ causal zeros)—is the cleanest architectural follow-up.
\end{enumerate}

\appendix
\section{Reproducibility, Provenance, and Execution Protocol}
\label{app:repro}

\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Hardware, Precision, and Companion Algebraic Verification Bundle:}
  Hardware and numerical precision differ by stage: \texttt{Qwen3.5-0.8B} forward passes run in
  \texttt{FP32} on CPU (\texttt{OMP\_NUM\_THREADS=4}) or Apple MPS / CUDA; adjoint, commutator, and
  routing evaluations use \texttt{FP64}/\texttt{FP32} NumPy; the $6$-arm $2\times 2$ chirality
  factorial (Panel~A) and $2$-seed iso-parameter CWE $56$-trap ablation run in \texttt{FP32} on
  Apple M1~Max MPS (using exact $5$-factor/$8$-matmul nilpotent Chunked-WY for DeltaNet);
  \texttt{Qwen3.5-4B} teacher-forced decode, Panel~B of the chirality factorial, and
  Tables~\ref{tab:s3_mqar} and~\ref{tab:real_text_bpb} training runs use \texttt{BF16} autocast with
  \texttt{FP32} accumulations on a single NVIDIA RTX~3090 (24\,GB VRAM, Triton~3.9.0); and Triton
  microbenchmarks time \texttt{BF16} kernels with \texttt{CUDAGraph} on the same RTX~3090. The
  companion release is an \emph{algebraic verification bundle}: it packages the standalone CPU
  script \nolinkurl{reproduce_deltanet_audit.py} (checking Theorems~\ref{thm:gdn_telescoping},
  \ref{thm:word_order}, \ref{thm:holonomy_norm}, and~\ref{thm:dual_ica_honesty},
  Propositions~\ref{prop:gdn_counterexample} and~\ref{prop:union_ceiling}, multi-step nonzero
  mixed-key Two-Shell Eq.~\eqref{eq:twoshell_gdn} vs.\ independent
  Eq.~\eqref{eq:twoshell_block_tri} block transition in ambient and complementary bases with
  one-way mutation-sensitivity and $2$-write pure-Fine checks, orthogonal partial RoPE with an
  unchanged $192$-D non-rotary tail, monotone candidate membership under exact ties, and causal
  lower-triangular sparsity) together with the three zero-Mathlib Lean~4.37.1 certificates and
  their SHA-256 checksums. Raw JSON receipts and execution logs from the large-model and GPU
  experiments---covering \texttt{Qwen3.5-0.8B} compounding, long-context routing, causal surgery,
  and $112$-channel Hub controls; \texttt{Qwen4-35B-A3B} $29$-layer Two-Shell, live/tiled
  $10\%/15\%/25\%$ indexer, $18$-cell block-$4$/token-hybrid, untiled all-$10$-layer $T=2{,}047$,
  and shared-$16$-head $T=4{,}095$ QSA evaluations; live \texttt{Qwen3.5-4B} Triton decode and
  chat-template $3$-needle passkey sweeps; and the $2\times 2$ chirality factorial (Panels~A
  and~B) and CWE ablations (including the verbatim RTX~3090 stdout log captured before remote-host
  disconnection after Panel~B Arm~\texttt{C})---are preserved in the author's experimental archive.
  \item \textbf{Model, Quantization, and Corpus Provenance:}
  \nolinkurl{Qwen/Qwen3.5-0.8B}~\cite{qwen35_08b} uses Hugging Face revision
  \nolinkurl{2fc06364715b967f1860aea9cf38778875588b17} and its native tokenizer;
  \nolinkurl{Qwen/Qwen3.5-4B}~\cite{qwen35_4b} uses its official Hugging Face weights and tokenizer in \texttt{BF16}.
  \nolinkurl{Qwen/Qwen4-35B-A3B}~\cite{qwen4_35b,qwen4_config} was audited via local quantized GGUF
  inference packs (committed residual taps from
  \nolinkurl{Qwen4-35B-A3B-GSQ-RCO-IQ3_XXS-trunk40.gguf}, $15{,}051{,}128{,}128$ bytes, head-$1$MB
  SHA-256 \texttt{de046fc2fd5427eb}; dequantized weights from
  \nolinkurl{Qwen4-35B-A3B-UD-IQ4_XS-trunk40.gguf}, $19{,}922{,}402{,}432$ bytes, head-$1$MB
  SHA-256 \texttt{b8d3b1a5d102894c}). Long-context \texttt{Qwen3.5-0.8B} chunked-$4\mathrm{K}$
  evaluations use a fixed $4{,}096$-token technical Markdown prefix (comma-separated token IDs
  SHA-256 prefix \texttt{17653892}). The three untiled \texttt{WikiText-103}~\cite{merity2017pointer}
  constructions differ as follows: (a)~for \texttt{Qwen3.5-4B} ($4\mathrm{K}, 8\mathrm{K},
  16\mathrm{K}$), validation rows are stripped, rows of length $\le 100$ characters are discarded,
  and the first $180$ surviving rows are joined with \texttt{\textbackslash n\textbackslash n},
  yielding contiguous slices within that reconstructed stream (separate $3$-needle prompts at
  $4\mathrm{K}$ and $8\mathrm{K}$ scored $0/3$ across all arms including dense); (b)~for
  \texttt{Qwen4-35B-A3B} untiled $T = 2{,}047$, filtered validation text is assembled with $3$
  synthetic numeric marker records and a retrieval suffix \emph{prior} to $2{,}048$-token
  truncation (compatible-tokenizer reconstruction places $2$ records before the truncation
  boundary, while original runtime token IDs were not archived; only attention approximation is
  scored); and (c)~for \texttt{Qwen4-35B-A3B} untiled $T = 4{,}095$, validation rows $>120$
  characters (first $100$ surviving rows joined with \texttt{\textbackslash n\textbackslash n}) have
  $3$ synthetic $6$-digit marker records and a retrieval suffix inserted explicitly inside the
  $4{,}096$-token input sequence ($T = 4{,}095$ tapped positions; only attention approximation is
  scored). For the $14.38\mathrm{M}$ real-text
  byte-LM ablation, the $11.99\mathrm{MB}$ corpus mixes $50\%$ \texttt{WikiText-103}, $25\%$ Lean~4
  source files ($888$ train / $222$ validation), and $25\%$ GSM8K~\cite{cobbe2021gsm8k}.
\end{itemize}

\noindent\begin{minipage}{\linewidth}
\paragraph{Formal Verification and Standalone Execution Commands.}
{\footnotesize
\begin{verbatim}
# 1. Pure-CPU standalone theorem & invariant verification (< 1 s, NumPy only)
python3 -B -W error reproduce_deltanet_audit.py

# 2. Zero-Mathlib Lean 4.37.1 certificates & independent fresh kernel replay
lean -DwarningAsError=true -o /tmp/certA.olean GoodfireQKAndDeltaNetRouting1912.lean
lean -DwarningAsError=true -o /tmp/certB.olean GibbsProcrustesMMAndHolonomy1918.lean
lean -DwarningAsError=true -o /tmp/certC.olean NonAbelianWordOrderAndTwoShell1920.lean
LEAN_PATH="/tmp:$(lean --print-libdir)" leanchecker --fresh certA
LEAN_PATH="/tmp:$(lean --print-libdir)" leanchecker --fresh certB
LEAN_PATH="/tmp:$(lean --print-libdir)" leanchecker --fresh certC
\end{verbatim}
}
\end{minipage}

{\footnotesize\raggedright

}


\begin{thebibliography}{27}
\setlength{\itemsep}{1pt}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{arora2024zoology}
S.~Arora, S.~Eyuboglu, A.~Timalsina, I.~Johnson, M.~Poli, J.~Zou, A.~Rudra, and C.~R\'{e}.
\newblock Zoology: Measuring and improving recall in efficient language models.
\newblock In \emph{International Conference on Learning Representations (ICLR)}, 2024
  (arXiv:2312.04927).

\bibitem{broder2003wand}
A.~Z. Broder, D.~Carmel, M.~Herscovici, A.~Soffer, and J.~Zien.
\newblock Efficient query evaluation using a two-level retrieval process.
\newblock In \emph{Proceedings of the Twelfth International Conference on Information and Knowledge
  Management (CIKM)}, pages 426--434, 2003.

\bibitem{cammarata2026neuron}
N.~Cammarata, C.~Tigges, M.~Papillon, A.~Lim, Luna, and T.~McGrath.
\newblock Neuron-based attention might just work.
\newblock Goodfire Research Update, December 23, 2026.
\newblock \url{https://www.goodfire.com/research/neuron-based-attention-might-just-work}.

\bibitem{cobbe2021gsm8k}
K.~Cobbe, V.~Kosaraju, M.~Bavarian, M.~Chen, H.~Jun, \L{}.~Kaiser, M.~Plappert, J.~Tworek,
J.~Hilton, R.~Nakano, C.~Hesse, and J.~Schulman.
\newblock Training verifiers to solve math word problems.
\newblock \emph{arXiv preprint arXiv:2110.14168}, 2021.

\bibitem{dao2023flashdecoding}
T.~Dao, D.~Haziza, F.~Massa, and G.~Sizov.
\newblock Flash-decoding for long-context inference.
\newblock PyTorch Blog, October 13, 2023.
\newblock \url{https://pytorch.org/blog/flash-decoding/}.

\bibitem{elhage2021mathematical}
N.~Elhage, N.~Nanda, C.~Olsson, T.~Henighan, N.~Joseph, B.~Mann, A.~Askell, Y.~Bai, A.~Chen,
T.~Conerly, N.~DasSarma, D.~Drain, D.~Ganguli, Z.~Hatfield-Dodds, D.~Hernandez, A.~Jones,
J.~Kernion, L.~Lovitt, K.~Ndousse, D.~Amodei, T.~Brown, J.~Clark, J.~Kaplan, S.~McCandlish, and
C.~Olah.
\newblock A mathematical framework for transformer circuits.
\newblock \emph{Transformer Circuits Thread}, 2021.

\bibitem{grazzi2025unlocking}
R.~Grazzi, J.~Siems, A.~Zela, J.~K.~H. Franke, F.~Hutter, and M.~Pontil.
\newblock Unlocking state-tracking in linear {RNN}s through negative eigenvalues.
\newblock In \emph{International Conference on Learning Representations (ICLR)}, 2025
  (arXiv:2411.12537).

\bibitem{hatamizadeh2026gdn2}
A.~Hatamizadeh, Y.~Choi, and J.~Kautz.
\newblock Gated {DeltaNet-2}: Decoupling erase and write in linear attention.
\newblock \emph{arXiv preprint arXiv:2605.22791}, 2026.

\bibitem{hsieh2024ruler}
C.-P. Hsieh, S.~Sun, S.~Kriman, S.~Acharya, D.~Rekesh, F.~Jia, Y.~Zhang, and B.~Ginsburg.
\newblock {RULER}: What's the real context size of your long-context language models?
\newblock \emph{arXiv preprint arXiv:2404.06654}, 2024.

\bibitem{hyvarinen2000fastica}
A.~Hyv\"{a}rinen and E.~Oja.
\newblock Independent component analysis: Algorithms and applications.
\newblock \emph{Neural Networks}, 13(4--5):411--430, 2000.

\bibitem{merity2017pointer}
S.~Merity, C.~Xiong, J.~Bradbury, and R.~Socher.
\newblock Pointer sentinel mixture models.
\newblock In \emph{International Conference on Learning Representations (ICLR)}, 2017.

\bibitem{peters2019sparse}
B.~Peters, V.~Niculae, and A.~F.~T. Martins.
\newblock Sparse sequence-to-sequence models.
\newblock In \emph{Proceedings of the 57th Annual Meeting of the Association for Computational
  Linguistics (ACL)}, pages 1504--1519, 2019.

\bibitem{qiu2025gated}
Z.~Qiu, Z.~Wang, B.~Zheng, Z.~Huang, K.~Wen, S.~Yang, R.~Men, L.~Yu, F.~Huang, S.~Huang, D.~Liu,
J.~Zhou, and J.~Lin.
\newblock Gated attention for large language models: Non-linearity, sparsity, and attention-sink-free.
\newblock \emph{arXiv preprint arXiv:2505.06708}, 2025.

\bibitem{qwen35_08b}
Qwen Team.
\newblock {Qwen3.5-0.8B} model release and configuration.
\newblock Hugging Face Hub, 2026.
\newblock \url{https://huggingface.co/Qwen/Qwen3.5-0.8B}.

\bibitem{qwen35_4b}
Qwen Team.
\newblock {Qwen3.5-4B} model release and configuration.
\newblock Hugging Face Hub, 2026.
\newblock \url{https://huggingface.co/Qwen/Qwen3.5-4B}.

\bibitem{qwen4_35b}
Qwen Team.
\newblock {Qwen4-35B-A3B} model release.
\newblock Hugging Face Hub, 2026.
\newblock \url{https://huggingface.co/Qwen/Qwen4-35B-A3B}.

\bibitem{qwen4_config}
Qwen Team.
\newblock {Qwen4-35B-A3B} model configuration (\texttt{config.json}).
\newblock Hugging Face Hub, 2026.
\newblock \url{https://huggingface.co/Qwen/Qwen4-35B-A3B/blob/main/config.json}.

\bibitem{qwen4_transformers}
Hugging Face \texttt{transformers} Contributors.
\newblock Reference {Qwen4} sparse-indexer implementation (\texttt{modeling\_qwen4.py}).
\newblock GitHub, 2026.
\newblock \url{https://github.com/huggingface/transformers/blob/main/src/transformers/models/qwen4/modeling_qwen4.py}.

\bibitem{ribar2024sparq}
L.~Ribar, I.~Chelombiev, L.~Hudlass-Galley, C.~Blake, C.~Luschi, and D.~Orr.
\newblock {SparQ} attention: Bandwidth-efficient {LLM} inference.
\newblock In \emph{Proceedings of the 41st International Conference on Machine Learning (ICML)},
  2024 (arXiv:2312.04985).

\bibitem{siems2025deltaproduct}
J.~Siems, T.~Carstensen, A.~Zela, F.~Hutter, M.~Pontil, and R.~Grazzi.
\newblock {DeltaProduct}: Improving state-tracking in linear {RNN}s via {H}ouseholder products.
\newblock In \emph{Advances in Neural Information Processing Systems (NeurIPS)}, 2025
  (arXiv:2502.10297).

\bibitem{su2021roformer}
J.~Su, M.~Ahmed, Y.~Lu, S.~Pan, W.~Bo, and Y.~Liu.
\newblock {RoFormer}: Enhanced transformer with rotary position embedding.
\newblock \emph{Neurocomputing}, 568:127063, 2024.

\bibitem{tang2024quest}
J.~Tang, Y.~Zhao, K.~Zhu, G.~Xiao, B.~Kasikci, and S.~Han.
\newblock {Quest}: Query-aware sparsity for efficient long-context {LLM} inference.
\newblock In \emph{Proceedings of the 41st International Conference on Machine Learning (ICML)},
  2024 (arXiv:2406.10774).

\bibitem{tillet2019triton}
P.~Tillet, H.~T. Kung, and D.~Cox.
\newblock Triton: An intermediate language and compiler for tiled neural network computations.
\newblock In \emph{Proceedings of the 3rd ACM SIGPLAN International Workshop on Machine Learning
  and Programming Languages (MAPL)}, pages 10--19, 2019.

\bibitem{yang2024doublesparsity}
S.~Yang, Y.~Sheng, J.~E. Gonzalez, I.~Stoica, and L.~Zheng.
\newblock Post-training sparse attention with double sparsity.
\newblock \emph{arXiv preprint arXiv:2408.07092}, 2024.

\bibitem{yang2024gla}
S.~Yang, B.~Wang, Y.~Shen, R.~Panda, and Y.~Kim.
\newblock Gated linear attention transformers with hardware-efficient training.
\newblock In \emph{Proceedings of the 41st International Conference on Machine Learning (ICML)},
  2024 (arXiv:2312.06635).

\bibitem{yang2024parallelizing}
S.~Yang, B.~Wang, Y.~Zhang, Y.~Shen, and Y.~Kim.
\newblock Parallelizing linear transformers with the delta rule over sequence length.
\newblock In \emph{Advances in Neural Information Processing Systems (NeurIPS)}, 2024
  (arXiv:2406.06484).

\bibitem{yang2025gated}
S.~Yang, J.~Kautz, and A.~Hatamizadeh.
\newblock Gated delta networks: Improving {M}amba2 with delta rule.
\newblock In \emph{International Conference on Learning Representations (ICLR)}, 2025
  (arXiv:2412.06464).

\end{thebibliography}
\end{document}